\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Noise-Induced Spectral Outliers and Non-Monotonicity in SNR for High-Dimensional Mixture Models},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/small-snr-monotonicity-lean}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}

\title[Noise-Induced Outliers and SNR Non-Monotonicity]{Noise-Induced Spectral Outliers and Non-Monotonicity\\ in SNR for High-Dimensional Mixture Models}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{30 November 2026}


\begin{document}

\begin{abstract}
We answer negatively, by explicit counterexamples, the monotonicity and small-SNR sub-questions of the SolveAll problem \emph{Small-SNR no-outlier regime and monotonicity in SNR}, which poses them for every feasible Gram matrix. That problem is based on Section~1.3.2 of Ben~Arous, Gheissari, Huang, and Jagannath (\emph{Ann.\ Statist.}~54(4):1682--1711, 2026), a subsection whose results are presented for $C = k$, orthonormal means, and equal weights. There the authors state the expectation that each $G$ has a threshold SNR $\lambda_c(G)$ below which there are no outlier eigenvalues and above which there is at least one, and remark that their Corollary~1.8 leaves open the possibility of non-monotonicity of right-outlier existence in the SNR and that they have no result excluding outliers at small SNR; they state no conjecture. The sub-questions concern the effective right-outlier spectra $\calO_H(\beta, G)$ and $\calO_I(\beta, G)$ of the empirical Hessian and gradient-covariance (Fisher) matrices in high-dimensional $C$-class logistic regression for a $k$-component Gaussian mixture model with aspect ratio $\phi \in (0, \infty)$, signal-to-noise ratio (SNR) $\beta > 0$, and feasible summary Gram matrix $G = (x, \mu)^{\mathsf{T}}(x, \mu) \in \R^{(C+k) \times (C+k)}$.

First, we give a self-contained, Lean-formalized proof of the classical existence and uniqueness (Marchenko and Pastur, 1967; Silverstein and Bai, 1995), and of bounded support, of the effective bulk probability law $\nu_M(\beta, G)$ ($M \in \{H, I\}$) solving the Stieltjes fixed-point equation on $\C^+$, together with real-axis spectral-edge bounds and the determinant factorization $\det(z I_q - F^M(z, G)) = (\beta\phi t)^{-q}\det(I_q - \phi t\,\Delta^M(t))$ for $t = -S_M(z)/(\beta\phi)$, valid whenever $t f_b^M \le c_0 < 1$. Second, we give counterexamples to all four properties asked about in the SolveAll formulation---both the existence of a small-SNR no-outlier regime ($\exists\,\beta_0(G) > 0$ such that $\calO_M(\beta, G) = \varnothing$ for $0 < \beta < \beta_0$) and monotonicity of outlier existence in $\beta$ ($\beta_1 \le \beta_2 \Rightarrow \mathbf{1}\{\calO_M(\beta_1, G) \neq \varnothing\} \le \mathbf{1}\{\calO_M(\beta_2, G) \neq \varnothing\}$), for both $M = H$ and $M = I$---using a single explicit feasible witness ($C = 4$, $k = 1$, $\phi = 25$, $G_A = \diag(\bigl(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\bigr), 1, 1, 0)$). This witness is degenerate: its class mean is $\mu_1 = 0$ and its parameter columns satisfy $x_\alpha = x_1 = x_2$. It is admissible because the problem asks about every fixed feasible $G \succeq 0$, but for $\calO_H$ the refutation is a tie case: by the analytic argument of Proposition~\ref{prop:OH-nondeg} (not Lean-formalized; one preliminary step is only sketched), a small-SNR no-outlier regime for $\calO_H$ does exist whenever $x_\alpha \neq x_j$ for all $j \neq \alpha$, and we prove no $\calO_H$ counterexample for non-degenerate $G$. The mechanism is purely geometric: as $\beta \to 0^+$, the scaled noise $\beta^{-1/2} G_{[C],[C]}^{1/2} g_{[C]}$ saturates the nonlinear softmax onto a $120^\circ$ polyhedral cone, producing a selection-bias covariance spike $\E[\mathbf{1}_{\{\sqrt{3} u_1 \ge |u_2|\}}(u_1^2 - 1)] = \sqrt{3}/(4\pi) > 0$ that drives a BBP right outlier for all sufficiently small $\beta > 0$, whereas as $\beta \to \infty$ the softmax flattens and the outlier disappears. Third, to rule out rank-deficiency or zero-mean degeneracy objections, we construct a strictly positive-definite witness ($C = 3$, $k = 1$, $\phi = 100$, $G_B(\varepsilon) = \diag(1, 1, 1, \varepsilon^2) \succ 0$ with orthonormal $x_1, x_2, x_3$ and nonzero class mean $\mu_1 = \varepsilon e_4$, for a suitable non-explicit $\varepsilon > 0$) that refutes both the small-SNR no-outlier regime and SNR-monotonicity for $\calO_I$. Both witnesses lie outside the standing assumptions of Section~1.3.2 of the source ($C = k$, orthonormal means, equal weights): they show that the expected threshold behaviour for right outliers fails once these assumptions are dropped, and whether it holds under them is not settled here. All three main theorems, together with their analytical foundations (PSD square roots, complex Stieltjes inversion, Cauchy representation, Helly selection, and $O(q)$-invariant Gaussian integration), are formalized in Lean~4 (\code{Proof.lean}, 15,936 lines, in a companion repository); the author's local build reports that the three exported theorems depend only on the standard axioms \code{[propext, Classical.choice, Quot.sound]}. The exported statements of the two counterexample theorems are existential (the concrete witnesses appear in the proofs), and the formalization uses its own definitions of complex numbers, the exponential, integrals, Gaussian expectation, and probability laws rather than Mathlib's. In a separate section clearly distinguished from the Lean-verified core, we also give analytic arguments (not formalized) for two positive small-SNR phase-boundary results---universal small-SNR absence of outliers for $\phi < 1/2$, and small-SNR absence of $\calO_H$-outliers at every $\phi > 0$ whenever $x_\alpha \neq x_j$ for all $j \neq \alpha$ (including all $G \succ 0$)---and present reproducible numerical cross-validation including finite-$d$ empirical spectra and numerical evidence (not a proof) of strictly positive-definite $C=2, k=2$ non-monotonicity, computed only at the five sampled values $\phi \in \{0.01, 0.1, 0.4, 1, 10\}$; non-monotonicity at arbitrary $\phi > 0$ is not established.
\end{abstract}

\maketitle

\section{Introduction, Problem Statement, and Main Results}\label{sec:intro}

Understanding the local Hessian and gradient-covariance geometry of empirical risk landscapes in high-dimensional classification is central to analyzing the dynamics of stochastic gradient descent (SGD) and the emergence of informative spectral directions. In a recent study of high-dimensional multi-class Gaussian mixture models (GMMs), Ben~Arous, Gheissari, Huang, and Jagannath~\cite{BGHJ2026} derived an \emph{effective spectral theory} characterizing the asymptotic bulk law and isolated right outliers of the empirical Hessian ($M = H$) and empirical gradient-covariance / Fisher ($M = I$, denoted $G$ in~\cite{BGHJ2026}) matrices at an arbitrary parameter state $x = (x_1, \dots, x_C)$ through a low-dimensional summary Gram matrix $G = (x, \mu)^{\mathsf{T}}(x, \mu)$. While they established the emergence of right outliers at sufficiently high signal-to-noise ratio (SNR) for orthonormal means~\cite[Corollary~1.8]{BGHJ2026}, they stated only an expectation that each $G$ has a threshold $\lambda_c(G)$ with no outlier eigenvalues below it and at least one above it, remarked that Corollary~1.8 ``leaves open the possibility of bizarre scenarios like non-monotonicity'' of right-outlier existence in the SNR, and noted that they have no result excluding outliers at small SNR~\cite[Section~1.3.2]{BGHJ2026}. All results of that subsection are presented for $C = k$, orthonormal means, and equal weights.

\subsection{The Effective Spectral Model and Open Problem}\label{subsec:problem-statement}
We adopt the verbatim notation of the SolveAll problem statement~\cite{SolveAllSNR} (the page is login-gated, accessed 2026; its statement is restated below), which translates~\cite[Definitions~1.1--1.2 and Eqs.~(1.5)--(1.11)]{BGHJ2026} (equation numbers as in arXiv v3) with $\lambda \mapsto \beta$, $M \in \{H, G\} \mapsto \{H, I\}$, $C(b) \mapsto c(b)$, and $\mathbf{1}_{\alpha = b} \mapsto \mathbf{1}_{\{c(b) = \alpha\}}$, and keeps only outliers to the right of the bulk.

Fix integers $C, k \ge 1$, mixture weights $p_1, \dots, p_k > 0$ with $\sum_{b=1}^k p_b = 1$, a class assignment map $c : [k] \to [C]$, and an aspect ratio $\phi \in (0, \infty)$ (where $[m] := \{1, \dots, m\}$). In ambient dimension $d \ge 1$, collect class means $\mu = (\mu_1, \dots, \mu_k) \in \R^{d \times k}$ and parameter vectors $x = (x_1, \dots, x_C) \in \R^{d \times C}$. For SNR parameter $\beta > 0$, data are generated by
\[
  B \sim \mathrm{Cat}(p_1, \dots, p_k), \qquad Y = \mu_B + \beta^{-1/2} \xi, \qquad \xi \sim N(0, I_d),
\]
with observed class label $c(B) \in [C]$. Set $q := C + k$ and define the summary Gram matrix
\begin{equation}\label{eq:gram-def}
  G := (x, \mu)^{\mathsf{T}} (x, \mu) \in \R^{q \times q}.
\end{equation}
Call $G \in \R^{q \times q}$ \emph{feasible} if~\eqref{eq:gram-def} holds for some ambient dimension $d \ge 1$ and matrices $x \in \R^{d \times C}$, $\mu \in \R^{d \times k}$ (equivalently, $G$ is symmetric positive semidefinite, $G \succeq 0$; see Section~\ref{sec:lean}).

Fix a class index $\alpha \in [C]$. For $u \in \R^C$, let $\sm_\alpha(u) := \exp(u_\alpha) / \sum_{j=1}^C \exp(u_j)$ denote the $\alpha$-th softmax probability. Indexing the first $C$ rows/columns of $G$ by $[C]$ (corresponding to $x_1, \dots, x_C$) and the last $k$ columns by $C + [k]$ (corresponding to $\mu_1, \dots, \mu_k$), write $G_{[C],[C]} := (G_{ij})_{i,j \in [C]} = x^{\mathsf{T}} x$ and $G_{[C], b} := (G_{i, C+b})_{i \in [C]} = x^{\mathsf{T}} \mu_b$ for $b \in [k]$. For $g \sim N(0, I_q)$ with prefix $g_{[C]} = (g_1, \dots, g_C)^{\mathsf{T}}$, define the nonnegative bounded weights
\begin{align}
  f_b^H(\beta^{-1/2} g; G) &:= \sm_\alpha\!\bigl(G_{[C], b} + G_{[C],[C]}^{1/2} \beta^{-1/2} g_{[C]}\bigr)\Bigl(1 - \sm_\alpha\!\bigl(G_{[C], b} + G_{[C],[C]}^{1/2} \beta^{-1/2} g_{[C]}\bigr)\Bigr), \label{eq:fH-def} \\
  f_b^I(\beta^{-1/2} g; G) &:= \Bigl(\mathbf{1}_{\{c(b) = \alpha\}} - \sm_\alpha\!\bigl(G_{[C], b} + G_{[C],[C]}^{1/2} \beta^{-1/2} g_{[C]}\bigr)\Bigr)^2, \label{eq:fI-def}
\end{align}
where $G_{[C],[C]}^{1/2}$ and $\sqrt{G}$ denote the unique symmetric positive semidefinite (PSD) matrix square roots.

For $M \in \{H, I\}$, the \emph{effective bulk law} $\nu_M(\beta, G)$ is the Borel probability measure on $\R$ whose Stieltjes transform $S_M(z) := \int_{\R} (\lambda - z)^{-1}\,d\nu_M(\lambda)$ ($z \in \C^+ := \{w \in \C : \im w > 0\}$) solves the fixed-point equation
\begin{equation}\label{eq:bulk-eq}
  1 + z S_M(z) = \phi \sum_{b=1}^k p_b\,\E\!\left[\frac{S_M(z)\,f_b^M(\beta^{-1/2} g; G)}{\beta\phi + S_M(z)\,f_b^M(\beta^{-1/2} g; G)}\right], \qquad z \in \C^+.
\end{equation}
For real $z > \sup\supp(\nu_M(\beta, G))$, the real-axis boundary value $S_M(z) = \lim_{\eta \to 0^+} S_M(z + i\eta) = \int_{\R} (\lambda - z)^{-1}\,d\nu_M(\lambda) < 0$ is well defined, and the symmetric matrix $F^M(z, G) \in \R^{q \times q}$ is given by
\begin{equation}\label{eq:FM-def}
  F^M_{ij}(z, G) := \beta\phi \sum_{b=1}^k p_b\,\E\!\left[\frac{f_b^M(\beta^{-1/2} g; G)}{\beta\phi + S_M(z)\,f_b^M(\beta^{-1/2} g; G)}\Bigl(\frac{g_i}{\sqrt{\beta}} + (\sqrt{G})_{i, C+b}\Bigr)\Bigl(\frac{g_j}{\sqrt{\beta}} + (\sqrt{G})_{j, C+b}\Bigr)\right].
\end{equation}
The \emph{effective right-outlier set} is
\begin{equation}\label{eq:OM-def}
  \calO_M(\beta, G) := \bigl\{ z \in \R : \det\bigl(z I_q - F^M(z, G)\bigr) = 0,\ z > \sup\supp(\nu_M(\beta, G)) \bigr\}, \qquad M \in \{H, I\}.
\end{equation}

The SolveAll problem~\cite{SolveAllSNR}, based on~\cite[Section~1.3.2]{BGHJ2026}, asks, for fixed feasible $G$, to characterize the dependence of right-outlier existence on $\beta$, and in particular to settle the following sub-questions (four properties when the small-SNR question is split by $M$). This paper answers only these sub-questions, negatively, and does not give the full characterization:
\begin{enumerate}[label=(\alph*)]
  \item \emph{SNR-monotonicity for $\calO_H$ and $\calO_I$:} Does
  \begin{equation}\label{eq:mono-q}
    0 < \beta_1 \le \beta_2 \implies \mathbf{1}\bigl\{\calO_M(\beta_1, G) \neq \varnothing\bigr\} \le \mathbf{1}\bigl\{\calO_M(\beta_2, G) \neq \varnothing\bigr\}
  \end{equation}
  hold for every fixed feasible $G$ (for $M = H$, and analogously for $M = I$)?
  \item \emph{Small-SNR no-outlier regime for $\calO_H$ and $\calO_I$:} Does there exist $\beta_0(G) > 0$ such that
  \begin{equation}\label{eq:small-snr-q}
    0 < \beta < \beta_0(G) \implies \calO_H(\beta, G) = \calO_I(\beta, G) = \varnothing\text{?}
  \end{equation}
\end{enumerate}

\subsection{Primary Source Attribution, Prior Art, and Subtle Conventions}\label{subsec:prior-art}
Direct full-text inspection of the upstream literature clarifies the exact provenance and status of this problem:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{Primary source.} Equations~\eqref{eq:fH-def}--\eqref{eq:OM-def} transcribe Ben~Arous, Gheissari, Huang, and Jagannath~\cite{BGHJ2026} (\emph{Ann.\ Statist.}~54(4):1682--1711, Aug.~2026; \code{arXiv:\allowbreak 2502.15655}), Section~1.3.1 (Definitions~1.1--1.2, Eqs.~(1.5)--(1.11)), with the restriction to right outliers $z > \sup\supp(\nu_M)$ taken from~\cite{SolveAllSNR}. The questions~\eqref{eq:mono-q}--\eqref{eq:small-snr-q} are the SolveAll formalization of two passages of~\cite[Section~1.3.2]{BGHJ2026}: before Corollary~1.8 the authors write that ``we expect there to be an associated $\lambda_c(G)$'' with no outlier eigenvalues below it and at least one above it, and after Corollary~1.8 they remark that it leaves open non-monotonicity of right-outlier existence in $\lambda$ and that they have no complementary result excluding outliers at small $\lambda$. Neither passage is stated as a conjecture, and all results of that subsection are presented for $C = k$, orthonormal means, and equal weights, whereas~\cite{SolveAllSNR} poses the questions for every feasible $G$. Their earlier companion paper~\cite{BGHJ2025} (\emph{Ann.\ Appl.\ Probab.}~35(4):2767--2822, Aug.~2025; \code{arXiv:\allowbreak 2310.03010}) studies SGD spectral alignment but contains neither the effective bulk/outlier fixed-point equations nor the small-SNR/monotonicity questions. In~\cite[Corollary~1.5]{BGHJ2026}, monotonicity and a sharp threshold are solved only at the origin $x = 0$ with orthonormal means and equal weights, where $f_b^M$ reduces to a constant and the problem collapses to a classical linear BBP transition.
  \item \textbf{Prior art and open status.} Directly after Corollary~1.8 of~\cite{BGHJ2026}, the authors cite Lu and Li~\cite[Section~4.3]{LuLi2019} as prior art demonstrating non-monotonicity and multiple phase transitions in the \emph{sampling/aspect ratio} $\phi$ for single-index spectral estimators (a distinct model and parameter from the SNR $\beta$ in multi-class GMM logistic regression). A comprehensive literature and registry audit conducted in November~2026---inspecting all works citing~\cite{BGHJ2025} and~\cite{BGHJ2026} indexed in OpenAlex (including~\cite{Annesi2025,Krzakala2026,MontanariSaeed2026,Tsiolis2026} and recent 2025--2026 works by the original authors) as well as public formalization registries---found no prior proof, counterexample, or formalization resolving~\eqref{eq:mono-q} or~\eqref{eq:small-snr-q}.
  \item \textbf{Notation and scope subtleties.} Three structural details govern a clean resolution:
  \begin{enumerate}[label=(\alph*)]
    \item \emph{Column shorthand:} Both~\cite[Eqs.~(1.7) and~(1.10)]{BGHJ2026} and~\cite{SolveAllSNR} abbreviate the $\mu$-column $C + b \in \{C+1, \dots, C+k\}$ by subscript $b$ in $G_{[C], b}$ and $(\sqrt{G})_{ib}$ (clarified as $j = C + c$ in~\cite[Lemma~3.6]{BGHJ2026}); we write $(\sqrt{G})_{i, C+b}$ explicitly.
    \item \emph{Joint Gaussian coupling when $x^{\mathsf{T}} \mu \neq 0$:} In the generative derivation $L^{\mathsf{T}} (x, \mu) = \sqrt{G}$ of~\cite[Eq.~(1.14) and Section~2.6]{BGHJ2026}, $x^{\mathsf{T}} Y = G_{[C], C+b} + \beta^{-1/2} (\sqrt{G})_{[C],[q]} g$, whereas both~\cite[Eq.~(1.7)]{BGHJ2026} and~\cite{SolveAllSNR} write $G_{[C], b} + G_{[C],[C]}^{1/2} \beta^{-1/2} g_{[C]}$ inside $f_b^M$. Marginally (and hence for the bulk law $\nu_M$), both have identical $N(0, G_{[C],[C]})$ distributions; jointly with $g$ inside $F^M$, they are \emph{identical} whenever $G$ is block-diagonal ($x^{\mathsf{T}} \mu = 0$), which holds for \emph{both} of our Lean-verified counterexamples (Theorems~\ref{thm:disproof-all-four} and~\ref{thm:disproof-OI-posdef}).
    \item \emph{Degenerate PSD $G \succeq 0$ vs.\ strictly positive-definite $G \succ 0$:} The verbatim statement~\cite{SolveAllSNR} asks only for feasible $G \succeq 0$, admitting $\mu_1 = 0$ and duplicate parameter rows $x_1 = x_2$. By contrast,~\cite[Section~1.3]{BGHJ2026} assumes distinct means, and~\cite[Sections~1.3.2 and~3.7]{BGHJ2026} take them orthonormal, with $C = k$ and equal weights in Section~1.3.2 (for orthonormal means~\cite[Corollary~1.8]{BGHJ2026} guarantees outliers for all sufficiently large $\beta$; Counterexample~A, which has no outliers at large $\beta$, uses $\mu_1 = 0$ instead). Neither of our witnesses satisfies the standing assumptions of~\cite[Section~1.3.2]{BGHJ2026} ($C = k$, orthonormal means, equal weights), so whether the expectation stated there holds under those assumptions is not decided here. We provide \emph{both} a single counterexample to all four properties in the SolveAll formulation (Theorem~\ref{thm:disproof-all-four}) and a strictly positive-definite, nonzero-mean refutation for $\calO_I$ (Theorem~\ref{thm:disproof-OI-posdef}), while explaining in Section~\ref{sec:complementary} why duplicate $x_1 = x_2$ is genuinely necessary for small-SNR failure of $\calO_H$ (Proposition~\ref{prop:OH-nondeg}, an analytic argument that is not formalized) and illustrating numerically (not proving) strictly positive-definite non-monotonicity for both $\calO_H$ and $\calO_I$ at five sampled values of $\phi$ (Section~\ref{subsec:numerics}).
  \end{enumerate}
\end{enumerate}

\subsection{Main Results (Formally Verified in Lean~4)}\label{subsec:main-results}
Our three main theorems are proved completely in Sections~\ref{sec:bulk}--\ref{sec:counterexample-B} and formally verified in \code{Proof.lean} under namespace \code{SolveAll.SmallSNRMonotonicity}; Section~\ref{sec:lean} states exactly what the exported Lean statements contain, and Remark~\ref{rem:mechanism} and Section~\ref{sec:complementary} are not formalized.

\begin{theorem}[Existence, uniqueness, and bounded support of the effective bulk law]\label{thm:bulk-exists-unique}
For every $C, k \ge 1$, mode $M \in \{H, I\}$, nonnegative weights $p_1, \dots, p_k \ge 0$ with $\sum_{b=1}^k p_b = 1$, class map $c : [k] \to [C]$, fixed class $\alpha \in [C]$, aspect ratio $\phi > 0$, SNR $\beta > 0$, and matrix $G \in \R^{(C+k) \times (C+k)}$ (in particular, every feasible Gram matrix $G \succeq 0$), there exists a unique Borel probability law $\nu_M(\beta, G)$ on $\R$ whose Stieltjes transform solves~\eqref{eq:bulk-eq} on $\C^+$ (\code{existsUnique\_effectiveBulkLaw}). Moreover, $\supp(\nu_M(\beta, G))$ is nonempty (\code{ProbLaw.support\_nonempty}) and bounded (hence compact, being closed by definition), contained in $[-(R_1 + 2), R_1 + 2]$ where $R_1 := \max\!\bigl(2,\, 2(1+\sqrt{\phi})(1+\sqrt{2\phi})/(\beta\phi) + 1\bigr)$ (\code{effectiveBulkLaw\_\allowbreak support\_\allowbreak bounded}, \code{exists\_\allowbreak bulkLaw\_\allowbreak of\_\allowbreak weight}).
\end{theorem}

Existence and uniqueness in Theorem~\ref{thm:bulk-exists-unique} are classical: $\nu_M(\beta, G)$ is the free multiplicative convolution of a Marchenko--Pastur law with the law of $f_J^M(\beta^{-1/2} g; G)$, $J \sim \mathrm{Cat}(p)$, which~\cite[Section~1.3.1]{BGHJ2026} recalls is well defined, citing~\cite{MP1967}; see also~\cite{SilversteinBai1995}. Our contribution to Theorem~\ref{thm:bulk-exists-unique} is a self-contained proof, formalized in Lean, together with the explicit support interval.

\begin{theorem}[A single counterexample to all four properties]\label{thm:disproof-all-four}
There exists a single feasible problem instance $(C, k, p, c, \alpha, \phi, G_A)$ satisfying $C, k \ge 1$, $p_b > 0$, $\sum_b p_b = 1$, $\phi > 0$, and $G_A = (x_A, \mu_A)^{\mathsf{T}}(x_A, \mu_A) \succeq 0$---namely $C = 4$, $k = 1$, $p_1 = 1$, $c(1) = 3$, $\alpha = 1$, $\phi = 25$, $d = 3$, $(x_A, \mu_A) = (e_1, e_1, e_2, e_3, 0) \in \R^{3 \times 5}$, and
\begin{equation}\label{eq:GA-def}
  G_A = \diag\!\left(\begin{pmatrix} 1 & 1 \\ 1 & 1 \end{pmatrix},\, 1,\, 1,\, 0\right) \in \R^{5 \times 5},
\end{equation}
which simultaneously refutes both the small-SNR no-outlier property~\eqref{eq:small-snr-q} and SNR-monotonicity~\eqref{eq:mono-q} for \emph{both} $M = H$ and $M = I$ (\code{disproof\_all\_four}). Specifically, for each $M \in \{H, I\}$:
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Small-SNR outlier persistence)} There exists $\beta_0 > 0$ such that $\calO_M(\beta, G_A) \neq \varnothing$ for every $\beta \in (0, \beta_0)$; in particular, there is no $\beta_0 > 0$ with $\calO_M(\beta, G_A) = \varnothing$ on $(0, \beta_0)$.
  \item \textup{(Failure of monotonicity in $\beta$)} There exist $0 < \beta_1 < \beta_2$ such that $\calO_M(\beta_1, G_A) \neq \varnothing$ while $\calO_M(\beta_2, G_A) = \varnothing$ (in fact $\calO_M(\beta, G_A) = \varnothing$ for all sufficiently large $\beta$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Strictly positive-definite, nonzero-mean refutation for $\calO_I$]\label{thm:disproof-OI-posdef}
There exists a strictly positive-definite feasible problem instance $(C, k, p, c, \alpha, \phi, G_B(\varepsilon))$ with $C = 3$, $k = 1$, $p_1 = 1$, $c(1) = 2$, $\alpha = 1$, $\phi = 100$, $d = 4$, orthonormal parameter columns $x_B = (e_1, e_2, e_3) \in \R^{4 \times 3}$, nonzero class mean $\mu_B(\varepsilon) = \varepsilon e_4 \neq 0$ for a suitable, non-explicit $\varepsilon > 0$ (chosen in Section~\ref{subsec:large-beta-B}), and
\begin{equation}\label{eq:GB-def}
  G_B(\varepsilon) = \diag(1, 1, 1, \varepsilon^2) \succ 0
\end{equation}
such that (\code{disproof\_O\_I\_posDef}):
\begin{enumerate}[label=(\roman*)]
  \item There exists $\beta_0 > 0$ such that $\calO_I(\beta, G_B(\varepsilon)) \neq \varnothing$ for every $\beta \in (0, \beta_0)$ (refuting the small-SNR no-outlier regime for $\calO_I$ even under $G \succ 0$ and $\mu_1 \neq 0$);
  \item There exist $0 < \beta_1 < \beta_2$ such that $\calO_I(\beta_1, G_B(\varepsilon)) \neq \varnothing$ while $\calO_I(\beta_2, G_B(\varepsilon)) = \varnothing$ (refuting SNR-monotonicity for $\calO_I$ even under $G \succ 0$ and $\mu_1 \neq 0$).
\end{enumerate}
\end{theorem}

\begin{remark}[Core geometric mechanism: noise-induced selection bias]\label{rem:mechanism}
Why do right outliers persist all the way down to $\beta \to 0^+$ even in the complete absence of signal? In both Theorems~\ref{thm:disproof-all-four} and~\ref{thm:disproof-OI-posdef}, the parameters $x_j$ are nonzero and fixed while the noise scale $\beta^{-1/2}$ diverges as $\beta \to 0^+$. Inside the nonlinear softmax $\sm_\alpha(G_{[C], b} + \beta^{-1/2} G_{[C],[C]}^{1/2} g_{[C]})$, sending $\beta \to 0^+$ sharpens the softmax into a hard-max indicator of a $120^\circ$ polyhedral cone $A = \{\sqrt{3}\, u_1 \ge |u_2|\}$ in rotated standard Gaussian coordinates $(u_1, u_2) \sim N(0, I_2)$. Conditioning isotropic Gaussian noise $u$ on an asymmetric cone tilts its second moment along the cone's symmetry axis:
\[
  \E\bigl[\mathbf{1}_A (u_1^2 - 1)\bigr] = \frac{\sqrt{3}}{4\pi} > 0.
\]
For sufficiently large aspect ratio $\phi$ (heuristically, exceeding $16\pi^2/9 \approx 17.55$ in the $\beta \to 0^+$ limit of the symmetric $120^\circ$ wedge), this purely noise-induced selection-bias covariance spike exceeds the bulk-edge BBP threshold and creates an isolated right outlier for all $0 < \beta < \beta_0$. As $\beta$ increases, $\beta^{-1/2} g \to 0$ flattens the softmax toward a constant, extinguishing the selection bias; for $G_A$ ($\mu_1 = 0$) the outlier disappears permanently for large $\beta$, while for $G_B(\varepsilon)$ ($\mu_1 = \varepsilon e_4 \neq 0$, $\varepsilon$ sufficiently small) the noise-induced outlier vanishes at an intermediate $\beta_2$, well before $\beta \asymp \varepsilon^{-2}$, where a signal outlier of the type of~\cite[Corollary~1.8]{BGHJ2026} is heuristically expected to re-emerge (this is not proved here, and~\cite[Corollary~1.8]{BGHJ2026} is proved there for orthonormal means).
\end{remark}

\section{Existence, Uniqueness, and Real-Axis Spectral-Edge Theory}\label{sec:bulk}

Throughout this section we fix $C, k \ge 1$, nonnegative weights $p = (p_1, \dots, p_k)$ with $\sum_{b=1}^k p_b = 1$, $\phi > 0$, $\beta > 0$, and continuous weight functions $W_b : \R^q \to [0, 1]$ ($b \in [k]$, $q = C + k$); for the problem of Section~\ref{sec:intro}, $W_b(g) := f_b^M(\beta^{-1/2} g; G)$ satisfies $0 \le W_b(g) \le 1$ everywhere (and $W_b \le 1/4$ for $M = H$). Denote the mixture Gaussian expectation by $\E_p[h] := \sum_{b=1}^k p_b \E_{g \sim N(0, I_q)}[h_b(g)]$.

\subsection{Complex Fixed-Point Contraction on \texorpdfstring{$\C^+$}{C+}}\label{subsec:contraction}
For any $z \in \C^+$ and $S \in \C^+$, set $\tau := -S^{-1} \in \C^+$ (so $S = -\tau^{-1}$ and $\im \tau = \im S / |S|^2 > 0$). Multiplying~\eqref{eq:bulk-eq} by $\tau$ and using the algebraic identity
\[
  \frac{\tau S W}{\beta\phi + S W} = \frac{-W}{\beta\phi - \tau^{-1} W} = \frac{-W\tau}{\beta\phi\tau - W} = -\frac{W}{\beta\phi} + \frac{W^2}{\beta\phi(W - \beta\phi\tau)}
\]
shows that~\eqref{eq:bulk-eq} is algebraically equivalent to the fixed-point equation $\tau = \Phi_z(\tau)$, where
\begin{equation}\label{eq:bulk-phi}
  \Phi_z(\tau) := z - \beta^{-1} \E_p[W] + \beta^{-1} \E_p\!\left[\frac{W^2}{W - \beta\phi\tau}\right], \qquad \tau \in \C^+.
\end{equation}
Taking imaginary parts of~\eqref{eq:bulk-phi} yields the exact identity (\code{bulkPhi\_im\_eq})
\begin{equation}\label{eq:bulk-phi-im}
  \im \Phi_z(\tau) = \im z + (\im \tau)\,\phi\,\E_p\!\left[\frac{W^2}{|W - \beta\phi\tau|^2}\right].
\end{equation}
Since $0 \le W \le 1$ and $|W - \beta\phi\tau| \ge \beta\phi\im\tau$,~\eqref{eq:bulk-phi-im} gives the immediate sandwich
\begin{equation}\label{eq:bulk-im-bounds}
  \im z \le \im \Phi_z(\tau) \le \im z + (\beta^2 \phi \im \tau)^{-1} \qquad (\tau \in \C^+).
\end{equation}

\begin{lemma}[Hyperbolic contraction of $\Phi_z$]\label{lem:hyperbolic}
Fix $z \in \C^+$ and set $q(z) := (\beta^2 \phi (\im z)^2 + 1)^{-1} \in (0, 1)$. For all $\tau_1, \tau_2 \in \C^+$ with $\im \tau_1 \ge \im z$ and $\im \tau_2 \ge \im z$,
\begin{equation}\label{eq:hyp-contraction}
  \frac{|\Phi_z(\tau_1) - \Phi_z(\tau_2)|}{\sqrt{\im \Phi_z(\tau_1)\,\im \Phi_z(\tau_2)}}
  \le q(z)\,\frac{|\tau_1 - \tau_2|}{\sqrt{\im \tau_1\,\im \tau_2}}.
\end{equation}
Consequently, $\Phi_z$ has a unique fixed point $\tau(z) \in \C^+$ (\code{existsUnique\_bulkTau}), which satisfies $\im z \le \im \tau(z) \le \im z + (\beta^2 \phi \im z)^{-1}$.
\end{lemma}

\begin{proof}
Subtracting~\eqref{eq:bulk-phi} at $\tau_1, \tau_2$ gives
\[
  \Phi_z(\tau_1) - \Phi_z(\tau_2) = (\tau_1 - \tau_2)\,\phi\,\E_p\!\left[\frac{W^2}{(W - \beta\phi\tau_1)(W - \beta\phi\tau_2)}\right].
\]
Set $K_j := (\im \tau_j)\,\phi\,\E_p[W^2 / |W - \beta\phi\tau_j|^2]$ ($j = 1, 2$), so that $\im \Phi_z(\tau_j) = \im z + K_j$ by~\eqref{eq:bulk-phi-im}, and $0 \le K_j \le (\beta^2 \phi \im z)^{-1}$ by~\eqref{eq:bulk-im-bounds} and $\im\tau_j \ge \im z$. Hence
\[
  \frac{K_j}{\im z + K_j} = \frac{1}{1 + (\im z)/K_j} \le \frac{1}{1 + \beta^2 \phi (\im z)^2} = q(z).
\]
Applying the triangle inequality and Cauchy--Schwarz to the expectation yields
\[
  |\Phi_z(\tau_1) - \Phi_z(\tau_2)|
  \le |\tau_1 - \tau_2|\,\phi\,\sqrt{\E_p\!\left[\frac{W^2}{|W - \beta\phi\tau_1|^2}\right] \E_p\!\left[\frac{W^2}{|W - \beta\phi\tau_2|^2}\right]}
  = |\tau_1 - \tau_2|\,\sqrt{\frac{K_1 K_2}{\im \tau_1\,\im \tau_2}}.
\]
Dividing both sides by $\sqrt{(\im z + K_1)(\im z + K_2)}$ produces~\eqref{eq:hyp-contraction}.

Uniqueness follows immediately because any fixed point $\tau \in \C^+$ satisfies $\im \tau = \im \Phi_z(\tau) \ge \im z$, and $q(z) < 1$ forces $|\tau_1 - \tau_2| = 0$. For existence, define iterates $\tau^{(0)} := z$, $\tau^{(n+1)} := \Phi_z(\tau^{(n)})$. By~\eqref{eq:bulk-im-bounds} and induction, $\im z \le \im \tau^{(n)} \le M := \im z + (\beta^2 \phi \im z)^{-1}$ for all $n \ge 0$. Iterating~\eqref{eq:hyp-contraction} gives $|\tau^{(n+1)} - \tau^{(n)}| \le M d_0\, q(z)^n$ where $d_0 := |\tau^{(1)} - \tau^{(0)}| / \sqrt{\im \tau^{(1)} \im \tau^{(0)}}$. Since $q(z) \in (0, 1)$, $(\tau^{(n)})$ is Cauchy and converges to a limit $\tau(z)$ with $\im\tau(z) \ge \im z > 0$, which is fixed by $\Phi_z$ by continuity (following from~\eqref{eq:hyp-contraction}).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:bulk-exists-unique}: Cauchy Representation and Helly Selection}\label{subsec:helly}
Define $S(z) := -\tau(z)^{-1} \in \C^+$ for $z \in \C^+$. We summarize the self-contained construction formalized in \code{Proof.lean} (Section~7.2--7.3):
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Holomorphicity and large-$|z|$ asymptotics:} Differentiating $\tau(z) = \Phi_z(\tau(z))$ gives $\tau'(z) = (1 - D(\tau(z), \tau(z)))^{-1}$, where $D(\tau_1, \tau_2) := \phi\,\E_p[W^2 / ((W - \beta\phi\tau_1)(W - \beta\phi\tau_2))]$ satisfies $|D(\tau(z), \tau(z))| \le q(z) < 1$ by the same Cauchy--Schwarz bound as Lemma~\ref{lem:hyperbolic}. Thus $S(z)$ is holomorphic on $\C^+$ with continuous derivative $S'(z) = \tau'(z)/\tau(z)^2$. Set $R_1 := \max\!\bigl(2,\, 2(1+\sqrt{\phi})(1+\sqrt{2\phi})/(\beta\phi) + 1\bigr)$. For all $z \in \C^+$ with $|z| \ge R_1$, the fixed-point equation yields the uniform tail estimates
  \[
    |z S(z) + 1| \le \frac{2(1 + \sqrt{\phi})^2}{|z|}, \qquad 0 < \im S(z) \le \frac{2(1 + \sqrt{\phi})^2 \im z}{|z|^2}.
  \]
  \item \emph{Regularized measures via Cauchy's rectangle theorem:} Fix $\eta > 0$. The positive continuous function $t \mapsto \im S(t + i\eta)$ decays as $O(\eta/t^2)$ for $|t| \ge R_1$. Applying Cauchy's theorem to $w \mapsto S(w + i\eta) + w^{-1}$ on the upper-half rectangle $[-R, R] \times [0, R]$ and letting $R \to \infty$ proves $\int_{-\infty}^\infty \im S(t + i\eta)\,dt = \pi$, with uniform tail bounds
  \[
    \frac{1}{\pi}\int_{-\infty}^{-R_1} \im S(t + i\eta)\,dt \le \frac{2(1+\sqrt{\phi})^2 \eta}{\pi R_1}, \qquad
    \frac{1}{\pi}\int_{R_1}^{\infty} \im S(t + i\eta)\,dt \le \frac{2(1+\sqrt{\phi})^2 \eta}{\pi R_1}.
  \]
  Thus $F_\eta(x) := \frac{1}{\pi} \int_{-\infty}^x \im S(t + i\eta)\,dt$ defines a smooth probability distribution function whose Stieltjes transform equals $S(z_0 + i\eta)$ for every $z_0 \in \C^+$, proved by applying Cauchy's rectangle theorem to $w \mapsto S(w + i\eta)/(w - z_0)$ on rectangles surrounding $z_0$ and integrating by parts:
  \[
    \int_{-\infty}^\infty \frac{F_\eta(t)}{(t - z_0)^2}\,dt = \frac{1}{\pi}\int_{-\infty}^\infty \frac{\im S(t + i\eta)}{t - z_0}\,dt = S(z_0 + i\eta).
  \]
  \item \emph{Helly selection and uniqueness:} Set $\eta_n := (n+1)^{-1}$. By Cantor diagonal extraction along an enumeration of $\Q$, a subsequence $F_{\eta_{\sigma(n)}}(q)$ converges for every $q \in \Q$ to a monotone limit $G(q) \in [0, 1]$, and its right-continuous regularization $F(x) := \inf_{q \in \Q,\, q > x} G(q)$ satisfies $F(x) = 0$ for all $x < -(R_1 + 1)$ and $F(x) = 1$ for all $x > R_1 + 1$ (since the $O(\eta_n)$ tails outside $[-R_1, R_1]$ vanish as $n \to \infty$). Hence the associated Borel probability law $\nu$ has compact support contained in $[-(R_1 + 2), R_1 + 2]$. Dominated convergence in the integration-by-parts kernel $F(t)/(t - z_0)^2$ gives $S_\nu(z_0) = \lim_{n\to\infty} S(z_0 + i\eta_{\sigma(n)}) = S(z_0)$ for every $z_0 \in \C^+$, proving existence. Uniqueness follows because any probability law $\mu$ solving~\eqref{eq:bulk-eq} satisfies $\tau_\mu(z) = -S_\mu(z)^{-1} = \tau(z)$ on $\C^+$ by Lemma~\ref{lem:hyperbolic}, so $S_\mu = S_\nu$ on $\C^+$, whence $\mu = \nu$ by Stieltjes--Perron inversion (\code{ProbLaw.eq\_of\_stieltjes\_eq}). \qed
\end{enumerate}

\subsection{Real-Axis Parametrization, Spectral-Edge Bounds, and Determinant Factorization}\label{subsec:real-axis}
To analyze right outliers cleanly without invoking Silverstein--Choi classification theorems, we reparametrize the real axis above $\sup\supp(\nu_M)$ by $t := -S_M(z)/(\beta\phi) > 0$. Define the real-axis bulk branch function, the bulk-edge stability functional, and the symmetric effective spike-deviation matrix by
\begin{align}
  z_0(t) &:= \frac{1}{\beta\phi t} + \frac{1}{\beta}\,\E_p\!\left[\frac{W}{1 - t W}\right], \label{eq:zZero-def} \\
  B(t) &:= \phi\,\E_p\!\left[\left(\frac{t W}{1 - t W}\right)^2\right], \label{eq:bFunc-def} \\
  \Delta^M_{ij}(t) &:= \sum_{b=1}^k p_b\,\E\!\left[\frac{f_b^M}{1 - t f_b^M}\Bigl(\bigl(g_i + \sqrt{\beta}(\sqrt{G})_{i,C+b}\bigr)\bigl(g_j + \sqrt{\beta}(\sqrt{G})_{j,C+b}\bigr) - \delta_{ij}\Bigr)\right], \label{eq:delta-def}
\end{align}
whenever $t > 0$ satisfies $\sup_{b, g} t W_b(g) \le c_0 < 1$ (where $\delta_{ij}$ is the Kronecker delta).

\begin{lemma}[Exact difference formula and monotonicity of $B$]\label{lem:zZero-diff}
If $t_1, t_2 > 0$ satisfy $t_j W_b(g) \le c_0 < 1$ everywhere ($j = 1, 2$), then (\code{zZero\_diff\_formula}, \code{bFunc\_mono})
\begin{equation}\label{eq:zZero-diff}
  z_0(t_1) - z_0(t_2) = \frac{t_2 - t_1}{\beta\phi t_1 t_2}\left(1 - \phi\,\E_p\!\left[\frac{t_1 W}{1 - t_1 W}\,\frac{t_2 W}{1 - t_2 W}\right]\right),
\end{equation}
and $t \mapsto B(t)$ is nondecreasing on $[0, t_2]$.
\end{lemma}

\begin{proof}
Direct pointwise algebra gives
\[
  \frac{W}{1 - t_1 W} - \frac{W}{1 - t_2 W} = \frac{(t_1 - t_2) W^2}{(1 - t_1 W)(1 - t_2 W)} = \frac{t_1 - t_2}{t_1 t_2}\,\frac{t_1 W}{1 - t_1 W}\,\frac{t_2 W}{1 - t_2 W},
\]
which combines with $(\beta\phi t_1)^{-1} - (\beta\phi t_2)^{-1} = (t_2 - t_1)/(\beta\phi t_1 t_2)$ to yield~\eqref{eq:zZero-diff}. Monotonicity of $B$ follows from monotonicity of $t \mapsto t w / (1 - t w)$ for $w \ge 0$ and $t w < 1$.
\end{proof}

\begin{proposition}[Spectral-edge upper bound and exact branch identification]\label{prop:branch-id}
Let $\nu = \nu_M(\beta, G)$ be the unique effective bulk law from Theorem~\ref{thm:bulk-exists-unique}. Suppose $t_1 > 0$ satisfies $t_1 W_b(g) \le c_0 < 1$ everywhere and $B(t_1) < 1$. Then:
\begin{enumerate}[label=(\roman*)]
  \item $\sup\supp(\nu) \le z_0(t_1)$ (\code{effectiveBulkLaw\_sSup\_le\_zZero});
  \item For every $t \in (0, t_1)$, $z_0(t) > \sup\supp(\nu)$ and $S_\nu(z_0(t)) = -\beta\phi t$ (\code{effectiveBulkLaw\_branch\_id}).
\end{enumerate}
\end{proposition}

\begin{proof}
Set $a := \beta\phi$ and $\tau_1 := (a t_1)^{-1} > 0$, so $a\tau_1 = t_1^{-1} > W_b(g)$ everywhere.

\emph{Step~1: $\re \tau(x + i\eta) > \tau_1$ for every $x > z_0(t_1)$ and $\eta > 0$.} Suppose for contradiction that $\re \tau(u + i\eta) = \tau_1$ for some $u > z_0(t_1)$. Write $\tau = \tau_1 + i v$ ($v > 0$). Taking real parts of~\eqref{eq:bulk-phi} at $z = u + i\eta$ gives
\[
  \tau_1 = u - \beta^{-1}\E_p[W] + \beta^{-1}\E_p\!\left[\frac{W^2 (W - a\tau_1)}{(W - a\tau_1)^2 + (a v)^2}\right].
\]
Since $W - a\tau_1 < 0$, increasing the denominator by $(av)^2 \ge 0$ makes the negative quotient \emph{larger} (less negative):
\[
  \frac{W^2 (W - a\tau_1)}{(W - a\tau_1)^2 + (a v)^2} \ge \frac{W^2}{W - a\tau_1} = -\frac{t_1 W^2}{1 - t_1 W}.
\]
Because $W + t_1 W^2/(1 - t_1 W) = W/(1 - t_1 W)$, this forces $\tau_1 \ge u - \beta^{-1}\E_p[W/(1 - t_1 W)]$, i.e.\ $u \le z_0(t_1)$, a contradiction. On the other hand, as $u \to +\infty$ with $\eta > 0$ fixed,~\eqref{eq:bulk-phi} gives $\re \tau(u + i\eta) \ge u - \beta^{-1} - (\beta a\eta)^{-1} > \tau_1$ for large $u$. Since $u \mapsto \re\tau(u + i\eta)$ is Lipschitz continuous (by Lemma~\ref{lem:hyperbolic}), the intermediate value theorem forces $\re\tau(x + i\eta) > \tau_1$ for all $x > z_0(t_1)$.

\emph{Step~2: Linear-in-$\eta$ bound on $\im S(x + i\eta)$ and support exclusion.} For any $x > z_0(t_1)$ and $\eta > 0$, Step~1 gives $a\re\tau(x+i\eta) - W > a\tau_1 - W = t_1^{-1}(1 - t_1 W) > 0$, hence
\[
  \phi\,\E_p\!\left[\frac{W^2}{|W - a\tau(x+i\eta)|^2}\right]
  \le \phi\,\E_p\!\left[\frac{W^2}{(a\tau_1 - W)^2}\right] = B(t_1) < 1.
\]
Substituting this into~\eqref{eq:bulk-phi-im} gives $\im\tau(x+i\eta) \le (1 - B(t_1))^{-1}\eta$, and since $|\tau(x+i\eta)| \ge \re\tau(x+i\eta) > \tau_1$,
\[
  \im S(x + i\eta) = \frac{\im\tau(x+i\eta)}{|\tau(x+i\eta)|^2} \le \frac{\eta}{(1 - B(t_1))\tau_1^2} =: C_{\mathrm{bd}}\,\eta.
\]
For any $[c, d] \subset (z_0(t_1), \infty)$, integrating this bound over $[c, d]$ against the Poisson-kernel identity $\int_c^d \im S_\nu(x + i\eta)\,dx = \int_{\R} \bigl(F_\nu(d + \eta u) - F_\nu(c + \eta u)\bigr)(1 + u^2)^{-1}\,du$ and letting $\eta \to 0^+$ shows $F_\nu$ is constant on $(z_0(t_1), \infty)$, proving $\sup\supp(\nu) \le z_0(t_1)$.

\emph{Step~3: Branch identification for $t \in (0, t_1)$.} By Lemma~\ref{lem:zZero-diff} and Cauchy--Schwarz,
\[
  \phi\,\E_p\!\left[\frac{t W}{1 - t W}\,\frac{t_1 W}{1 - t_1 W}\right] \le \sqrt{B(t)\,B(t_1)} \le B(t_1) < 1,
\]
so~\eqref{eq:zZero-diff} gives $z_0(t) > z_0(t_1) \ge \sup\supp(\nu)$. Set $x := z_0(t)$ and $\tau_0 := (a t)^{-1}$. Direct substitution verifies the real fixed-point identity $\tau_0 = \Phi_x(\tau_0)$. For any $\eta > 0$, subtracting $\tau_0 = \Phi_x(\tau_0)$ from $\tau = \tau(x + i\eta) = \Phi_{x+i\eta}(\tau)$ yields
\[
  (\tau - \tau_0)\bigl(1 - D(\tau, \tau_0)\bigr) = i\eta,
\]
where by Cauchy--Schwarz and~\eqref{eq:bulk-phi-im} (which gives $\phi\,\E_p[W^2/|W - a\tau|^2] = 1 - \eta/\im\tau < 1$),
\[
  |D(\tau, \tau_0)| \le \sqrt{\phi\,\E_p\!\left[\frac{W^2}{|W - a\tau|^2}\right]}\,\sqrt{\phi\,\E_p\!\left[\frac{W^2}{(W - a\tau_0)^2}\right]} \le \sqrt{B(t)} < 1.
\]
Therefore $|\tau(x + i\eta) - \tau_0| \le \eta / (1 - \sqrt{B(t)}) \to 0$ as $\eta \to 0^+$. Passing to the limit in $S_\nu(x + i\eta) = -\tau(x + i\eta)^{-1}$ gives $S_\nu(z_0(t)) = -\tau_0^{-1} = -\beta\phi t$.
\end{proof}

\begin{proposition}[IVT upper bound on $t(x)$ when $B(t_2) > 1$]\label{prop:ivt-ub}
Let $\nu = \nu_M(\beta, G)$ be the unique effective bulk law. Suppose $t_2 > 0$ satisfies $t_2 W_b(g) \le c_0 < 1$ everywhere and $B(t_2) > 1$. Then every $x > \sup\supp(\nu)$ satisfies
\[
  t(x) := -\frac{S_\nu(x)}{\beta\phi} < t_2 \qquad (\code{effectiveBulkLaw\_t\_lt\_of\_bFunc\_gt\_one}).
\]
\end{proposition}

\begin{proof}
First, note that for any $x > \sup\supp(\nu)$ whose parameter $t(x) = -S_\nu(x)/(\beta\phi)$ satisfies $t(x) W_b(g) \le c_0 < 1$ everywhere, passing $\eta \to 0^+$ in the real part of~\eqref{eq:bulk-eq} at $z = x + i\eta$ (uniformly justified because $|\beta\phi + S_\nu(x + i\eta) W_b(g)| \ge \beta\phi(1 - c_0)/2$ for small $\eta$) yields $1 - \beta\phi t(x)\, x = -\phi\,\E_p[t(x) W / (1 - t(x) W)]$, i.e.\ $x = z_0(t(x))$ (\code{effectiveBulkLaw\_stieltjesReal\_eq\_zZero}).

Suppose for contradiction that $t(x_0) \ge t_2$ for some $x_0 > \sup\supp(\nu)$. Since $\supp(\nu)$ is compact, $x \mapsto t(x)$ is continuous on $(\sup\supp(\nu), \infty)$ and $t(x) \to 0$ as $x \to +\infty$. Pick $X_{\mathrm{big}} > x_0$ with $t(X_{\mathrm{big}}) < t_2 / 2$. By the intermediate value theorem on $[x_0, X_{\mathrm{big}}]$, there exists $x_2 \in [x_0, X_{\mathrm{big}}]$ with $t(x_2) = t_2$, and hence $x_2 = z_0(t_2)$.

Next, set $\delta := (B(t_2) - 1)(1 - c_0)^3 / (2\phi t_2 + 1) > 0$ and $t_1 := \max(t_2/2, t_2 - \delta) \in [t_2/2, t_2)$. Pointwise,
\[
  \left(\frac{t_2 W}{1 - t_2 W}\right)^2 - \frac{t_1 W}{1 - t_1 W}\,\frac{t_2 W}{1 - t_2 W}
  = \frac{t_2 W^2 (t_2 - t_1)}{(1 - t_1 W)(1 - t_2 W)^2}
  \le \frac{t_2 \delta}{(1 - c_0)^3},
\]
so $\phi\,\E_p\bigl[\frac{t_1 W}{1 - t_1 W}\frac{t_2 W}{1 - t_2 W}\bigr] \ge B(t_2) - \phi t_2 \delta / (1 - c_0)^3 > B(t_2) - (B(t_2) - 1)/2 > 1$. By~\eqref{eq:zZero-diff}, this forces $z_0(t_1) < z_0(t_2) = x_2$. Yet $t(X_{\mathrm{big}}) < t_2/2 \le t_1 < t_2 = t(x_2)$, so applying the intermediate value theorem a second time on $[x_2, X_{\mathrm{big}}]$ yields $x_1 \in [x_2, X_{\mathrm{big}}]$ with $t(x_1) = t_1$ and thus $x_1 = z_0(t_1) < x_2$, contradicting $x_1 \ge x_2$.
\end{proof}

\begin{proposition}[Exact determinant factorization]\label{prop:det-factor}
Let $\nu = \nu_M(\beta, G)$ and $z > \sup\supp(\nu)$, and write $t := -S_\nu(z)/(\beta\phi) > 0$. If $t f_b^M(\beta^{-1/2} g; G) \le c_0 < 1$ everywhere, then
\begin{equation}\label{eq:mat-factor}
  z I_q - F^M(z, G) = \frac{1}{\beta\phi t}\bigl(I_q - \phi t\,\Delta^M(t)\bigr),
\end{equation}
and consequently (\code{mem\_effectiveRightOutliers\_iff\_det\_delta})
\begin{equation}\label{eq:det-factor}
  z \in \calO_M(\beta, G) \iff \det\bigl(I_q - \phi t\,\Delta^M(t)\bigr) = 0.
\end{equation}
In particular, if $t_1 > 0$ satisfies $t_1 f_b^M \le c_0 < 1$ and $B(t_1) < 1$, then for every $t \in (0, t_1)$, $z_0(t) \in \calO_M(\beta, G)$ if and only if $\det(I_q - \phi t\,\Delta^M(t)) = 0$ (\code{zZero\_mem\_effectiveRightOutliers\_iff}).
\end{proposition}

\begin{proof}
Because $S_\nu(z) = -\beta\phi t$, we have $\beta\phi + S_\nu(z) f_b^M = \beta\phi(1 - t f_b^M)$ and
\[
  z = z_0(t) = (\beta\phi t)^{-1} + \beta^{-1}\E_p\!\left[\frac{f_b^M}{1 - t f_b^M}\right].
\]
Substituting both identities into~\eqref{eq:FM-def} and pulling out $\beta^{-1}$ from $(g_i/\sqrt{\beta} + (\sqrt{G})_{i,C+b})(g_j/\sqrt{\beta} + (\sqrt{G})_{j,C+b})$ gives
\[
  z\,\delta_{ij} - F^M_{ij}(z, G)
  = \frac{\delta_{ij}}{\beta\phi t} - \frac{1}{\beta}\,\Delta^M_{ij}(t)
  = \frac{1}{\beta\phi t}\bigl(\delta_{ij} - \phi t\,\Delta^M_{ij}(t)\bigr),
\]
which is~\eqref{eq:mat-factor}. Taking determinants cancels the positive factor $(\beta\phi t)^{-q}$, proving~\eqref{eq:det-factor}, and the final statement follows immediately from Proposition~\ref{prop:branch-id}(ii).
\end{proof}

\section{Exact 2D Cone-Softmax Toolkit and Selection-Bias Integrals}\label{sec:cone}

Both Counterexamples~A and~B reduce under explicit orthogonal rotations of $g \sim N(0, I_q)$ to a single two-dimensional cone-softmax function. For real parameters $m > 0$ and $\beta > 0$, define
\begin{equation}\label{eq:cone-softmax}
  s_m(\beta; x, y) := \Bigl(m + \exp\!\Bigl(-\frac{\sqrt{3}\,x - y}{\sqrt{2\beta}}\Bigr) + \exp\!\Bigl(-\frac{\sqrt{3}\,x + y}{\sqrt{2\beta}}\Bigr)\Bigr)^{-1}, \qquad (x, y) \in \R^2.
\end{equation}
Notice that $0 < s_m(\beta; x, y) \le m^{-1}$ and $s_m(\beta; x, -y) = s_m(\beta; x, y)$ everywhere. Denote the unnormalized 1D Gaussian density by $\gamma(t) := e^{-t^2/2}$ and its total mass by $Z_G := \int_{-\infty}^\infty e^{-t^2/2}\,dt$ ($= \sqrt{2\pi}$).

\begin{lemma}[Elementary rational bound $Z_G^2 < 7$]\label{lem:gaussZ-bound}
The Gaussian normalizing constant satisfies $0 < Z_G \le 1953/740$, and hence $Z_G^2 < 7$ (\code{gaussZ\_le}, \code{gaussZ\_sq\_lt\_seven}).
\end{lemma}

\begin{proof}
By evenness, $Z_G = 2\int_0^1 e^{-x^2/2}\,dx + 2\int_1^\infty e^{-x^2/2}\,dx$. On $[0, 1]$, $0 \le x^2/2 \le 1/2$ gives the alternating Taylor bound $e^{-x^2/2} \le 1 - x^2/2 + x^4/8$, whose integral on $[0, 1]$ is $1 - 1/6 + 1/40 = 103/120$. On $[1, \infty)$, completing the square gives $-x^2/2 = 9/8 - 3x/2 - (x - 3/2)^2/2 \le 9/8 - 3x/2$, so
\[
  \int_1^\infty e^{-x^2/2}\,dx \le \int_1^\infty e^{9/8 - 3x/2}\,dx = \frac{2}{3}\,e^{-3/8} \le \frac{2}{3}\cdot\frac{1}{1 + \tfrac{3}{8} + \tfrac{1}{2}(\tfrac{3}{8})^2} = \frac{2}{3}\cdot\frac{128}{185} = \frac{256}{555}.
\]
Therefore $Z_G \le 2(\tfrac{103}{120} + \tfrac{256}{555}) = \tfrac{1953}{740}$, and $(1953/740)^2 = 3{,}814{,}209 / 547{,}600 < 3{,}833{,}200 / 547{,}600 = 7$.
\end{proof}

\begin{lemma}[Uniform small-$\beta$ off-strip and large-$\beta$ compact limits]\label{lem:cone-limits}
Let $m > 0$.
\begin{enumerate}[label=(\roman*)]
  \item \textup{(Small-$\beta$ inside/outside cone; \code{coneSoftmax\_in\_cone}, \code{coneSoftmax\_out\_cone})} For every $\delta > 0$ and $\varepsilon > 0$, there exists $\beta_1 > 0$ such that for all $\beta \in (0, \beta_1)$:
  \begin{align*}
    \sqrt{3}\,x \ge |y| + \delta &\implies \bigl|s_m(\beta; x, y) - m^{-1}\bigr| \le \varepsilon, \\
    \sqrt{3}\,x \le |y| - \delta &\implies \bigl|s_m(\beta; x, y)\bigr| \le \varepsilon.
  \end{align*}
  \item \textup{(Large-$\beta$ flattening; \code{coneSoftmax\_large\_beta})} If $m \ge 1$, then for every $R > 0$ and $\varepsilon > 0$, there exists $\beta_0 > 0$ such that for all $\beta \ge \beta_0$ and all $(x, y) \in [-R, R]^2$,
  \[
    \bigl|s_m(\beta; x, y) - (m + 2)^{-1}\bigr| \le \varepsilon.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Using $e^{-u} \le u^{-1}$ and $e^u \ge 1 + u$ for $u > 0$: if $\sqrt{3}\,x \ge |y| + \delta$, both exponents in~\eqref{eq:cone-softmax} are at most $-\delta/\sqrt{2\beta}$, so $0 \le m^{-1} - s_m(\beta; x, y) \le 2 m^{-2} \sqrt{2\beta}/\delta$; if $\sqrt{3}\,x \le |y| - \delta$, at least one exponent is at least $\delta/\sqrt{2\beta}$, so $s_m(\beta; x, y) \le \sqrt{2\beta}/\delta$. For~(ii), on $[-R, R]^2$ both arguments satisfy $|\sqrt{3}\,x \pm y| \le 3 R$; choosing $\sqrt{2\beta} \ge \max(3 R, 12 R/\varepsilon)$ gives $|e^{a/\sqrt{2\beta}} - 1| \le 6 R/\sqrt{2\beta}$ for $|a| \le 3 R$, whence $|s_m(\beta; x, y) - (m+2)^{-1}| \le 12 R/\sqrt{2\beta} \le \varepsilon$.
\end{proof}

\begin{proposition}[Exact 2D cone mass and selection-bias covariance spike]\label{prop:cone-integrals}
Let $(U_1, U_2) \sim N(0, I_2)$. Suppose $h_\beta : \R^2 \to \R$ ($\beta > 0$) is continuous, uniformly bounded ($|h_\beta(x, y)| \le M$), and satisfies for every $\delta > 0$ and $\varepsilon > 0$ that eventually as $\beta \to 0^+$:
\[
  \sqrt{3}\,x \ge |y| + \delta \implies |h_\beta(x, y) - c_0| \le \varepsilon, \qquad
  \sqrt{3}\,x \le |y| - \delta \implies |h_\beta(x, y)| \le \varepsilon.
\]
Then (\code{gaussExpect2D\_cone\_const\_limit}, \code{gaussExpect2D\_cone\_limit}):
\begin{equation}\label{eq:cone-limits}
  \lim_{\beta \to 0^+} \E\bigl[h_\beta(U_1, U_2)\bigr] = \frac{c_0}{3}, \qquad
  \lim_{\beta \to 0^+} \E\bigl[h_\beta(U_1, U_2)(U_1^2 - 1)\bigr] = \frac{c_0 \sqrt{3}}{2 Z_G^2} = \frac{c_0 \sqrt{3}}{4\pi}.
\end{equation}
\end{proposition}

\begin{proof}
We establish both limits directly in Cartesian coordinates (mirroring \code{Proof.lean} Section~5.5 without polar changes of variable).

\emph{First limit.} For $T > 0$, introduce the smooth 3-class cone indicator
\[
  \psi_T(x, y) := \Bigl(1 + e^{-(T/\sqrt{2})(\sqrt{3}\,x - y)} + e^{-(T/\sqrt{2})(\sqrt{3}\,x + y)}\Bigr)^{-1}.
\]
Under the $3 \times 3$ orthogonal matrix
\[
  Q_3 := \begin{pmatrix}
    \sqrt{2/3} & 0 & 1/\sqrt{3} \\
    -1/\sqrt{6} & 1/\sqrt{2} & 1/\sqrt{3} \\
    -1/\sqrt{6} & -1/\sqrt{2} & 1/\sqrt{3}
  \end{pmatrix},
\]
the standard Gaussian vector $Z = Q_3 (U_1, U_2, U_3)^{\mathsf{T}} \sim N(0, I_3)$ satisfies $\sm_1(T Z) = \psi_T(U_1, U_2)$. By permutation symmetry of $(Z_1, Z_2, Z_3)$ and $\sum_{j=1}^3 \sm_j(T Z) = 1$, we have the exact identity $\E[\psi_T(U_1, U_2)] = 1/3$ for every $T > 0$ (\code{gaussExpect\_coneSmooth}). For any $\varepsilon > 0$, set $B := M + |c_0| + 1$ and $\delta := \varepsilon\sqrt{3}\,Z_G / (16 B) > 0$. Fixing $T$ large enough that $2(|c_0| + 1) e^{-(T/\sqrt{2})\delta} < \varepsilon/8$, the difference $F_\beta(x, y) := h_\beta(x, y) - c_0 \psi_T(x, y)$ satisfies $|F_\beta| \le B$ globally and $|F_\beta| \le \varepsilon/4$ outside the strip $|\sqrt{3}\,x - |y|| < \delta$ for all sufficiently small $\beta > 0$. Splitting the inner $x$-integral for each fixed $y$ at $a \pm \delta/\sqrt{3}$ ($a := |y|/\sqrt{3}$) and using $(x^2 + 1) e^{-x^2/2} \le 2$ on the strip of width $2\delta/\sqrt{3}$ yields (\code{gaussExpect2D\_strip\_bound})
\[
  \bigl|\E[F_\beta(U_1, U_2)]\bigr| \le \frac{\varepsilon}{2} + \frac{4 B \delta}{\sqrt{3}\,Z_G} = \frac{3\varepsilon}{4} < \varepsilon,
\]
proving $\E[h_\beta(U_1, U_2)] \to c_0/3$.

\emph{Second limit.} For any $a \in \R$, the elementary antiderivative $\frac{d}{dx}(-x e^{-x^2/2}) = (x^2 - 1) e^{-x^2/2}$ evaluates the inner cone integral in closed form:
\begin{equation}\label{eq:inner-cone}
  \int_a^\infty (x^2 - 1) e^{-x^2/2}\,dx = \Bigl[-x e^{-x^2/2}\Bigr]_a^\infty = a e^{-a^2/2}.
\end{equation}
Evaluating~\eqref{eq:inner-cone} at $a(y) := |y|/\sqrt{3}$ and multiplying by $e^{-y^2/2}$ gives the exact outer integral
\begin{equation}\label{eq:outer-cone}
  \int_{-\infty}^\infty \frac{|y|}{\sqrt{3}}\, e^{-y^2/6}\, e^{-y^2/2}\,dy
  = \frac{2}{\sqrt{3}}\int_0^\infty y\, e^{-2 y^2/3}\,dy
  = \frac{2}{\sqrt{3}}\Bigl[-\frac{3}{4}\,e^{-2 y^2/3}\Bigr]_0^\infty
  = \frac{\sqrt{3}}{2}.
\end{equation}
For fixed $y \in \R$, split the inner $x$-integral of $\bigl(h_\beta(x, y) - c_0 \mathbf{1}_{\{x \ge a(y)\}}\bigr)(x^2 - 1) e^{-x^2/2}$ into $(-\infty, a - s]$, $[a - s, a + s]$, and $[a + s, \infty)$ with $s := \delta/\sqrt{3}$. Outside $[a - s, a + s]$, $|h_\beta - c_0 \mathbf{1}_{\{x \ge a\}}| \le \varepsilon/4$ for small $\beta$ (contributed mass $\le (\varepsilon/4)\int_{\R}(x^2+1)e^{-x^2/2}\,dx = (\varepsilon/2) Z_G$); on $[a - s, a + s]$, $|(h_\beta - c_0 \mathbf{1}_{\{x \ge a\}})(x^2 - 1) e^{-x^2/2}| \le 2(M + |c_0|)$ (contributed mass $\le 4(M + |c_0|) s$). Dividing by $Z_G$ and integrating over $y$ with respect to $Z_G^{-1} e^{-y^2/2}\,dy$ via Fubini's theorem and~\eqref{eq:outer-cone} yields
\[
  \Bigl|\E\bigl[h_\beta(U_1, U_2)(U_1^2 - 1)\bigr] - \frac{c_0 \sqrt{3}}{2 Z_G^2}\Bigr| \le \frac{\varepsilon}{2} + \frac{4(M + |c_0|)\delta}{\sqrt{3}\,Z_G} < \varepsilon
\]
for $\delta$ chosen sufficiently small.
\end{proof}

\begin{lemma}[2D polynomial Markov tail bounds]\label{lem:markov-2d}
Let $(U_1, U_2) \sim N(0, I_2)$, and let $F : \R^2 \to \R$ be continuous with $|F(x, y)| \le B$ on $\R^2$ and $|F(x, y)| \le \varepsilon$ on $[-R, R]^2$ ($B, \varepsilon \ge 0$, $R > 0$). Then (\code{gaussExpect2\_\allowbreak bounds\_\allowbreak of\_\allowbreak compact})
\[
  \bigl|\E[F(U_1, U_2)]\bigr| \le \varepsilon + \frac{2 B}{R^2}, \qquad
  \bigl|\E[F(U_1, U_2)(U_j^2 - 1)]\bigr| \le 2\varepsilon + \frac{6 B}{R^2} \quad (j = 1, 2).
\]
\end{lemma}

\begin{proof}
Since $x^2 + y^2 \ge R^2$ whenever $(x, y) \notin [-R, R]^2$, we have $|F(x, y)| \le \varepsilon + B(x^2 + y^2)/R^2$ everywhere on $\R^2$. Taking expectations with $\E[U_1^2] = \E[U_2^2] = 1$, $\E[U_1^4] = 3$, and $|U_j^2 - 1| \le U_j^2 + 1$ yields $\E[\varepsilon + B(U_1^2 + U_2^2)/R^2] = \varepsilon + 2 B / R^2$ and $\E[(\varepsilon + B(U_1^2 + U_2^2)/R^2)(U_j^2 + 1)] = 2\varepsilon + 6 B / R^2$.
\end{proof}

\section{Proof of Theorem~\ref{thm:disproof-all-four}: Counterexample A}\label{sec:counterexample-A}

Set $C = 4$, $k = 1$, $p_1 = 1$, $c(1) = 3$, $\alpha = 1$, $\phi = 25$, $d = 3$, $x_A = (e_1, e_1, e_2, e_3) \in \R^{3 \times 4}$, and $\mu_A = 0 \in \R^{3 \times 1}$ (in 0-based Lean indices: $\alpha_A = 0$, \code{cA 0 = 2}). Then $G_A = (x_A, \mu_A)^{\mathsf{T}}(x_A, \mu_A)$ equals~\eqref{eq:GA-def}, so $G_A$ is feasible. Its top-left $4 \times 4$ block and full $5 \times 5$ matrix have the explicit unique symmetric PSD square roots
\[
  R_{4A} := \begin{pmatrix}
    1/\sqrt{2} & 1/\sqrt{2} & 0 & 0 \\
    1/\sqrt{2} & 1/\sqrt{2} & 0 & 0 \\
    0 & 0 & 1 & 0 \\
    0 & 0 & 0 & 1
  \end{pmatrix}, \qquad
  R_{5A} := \diag(R_{4A}, 0),
\]
so $(G_A)_{[4], 5} = 0$ and $(\sqrt{G_A})_{i, 5} = 0$ for all $i \in [5]$.

\subsection{Orthogonal Reduction and Exact Diagonalization}\label{subsec:diag-A}
Introduce the $5 \times 5$ orthogonal matrix $Q_A$ ($Q_A^{\mathsf{T}} Q_A = I_5$) given by
\begin{equation}\label{eq:QA-def}
  Q_A := \begin{pmatrix}
    1/\sqrt{3} & 0 & 1/\sqrt{6} & 1/\sqrt{2} & 0 \\
    1/\sqrt{3} & 0 & 1/\sqrt{6} & -1/\sqrt{2} & 0 \\
    -1/\sqrt{6} & 1/\sqrt{2} & 1/\sqrt{3} & 0 & 0 \\
    -1/\sqrt{6} & -1/\sqrt{2} & 1/\sqrt{3} & 0 & 0 \\
    0 & 0 & 0 & 0 & 1
  \end{pmatrix}.
\end{equation}
Writing $g = Q_A u$ for $u = (u_1, \dots, u_5)^{\mathsf{T}} \sim N(0, I_5)$, direct multiplication gives
\[
  R_{4A} (Q_A u)_{[4]} = (z_0, z_0, z_1, z_2)^{\mathsf{T}},
\]
where $z_0 = \frac{2}{\sqrt{6}} u_1 + \frac{1}{\sqrt{3}} u_3$, $z_1 = -\frac{1}{\sqrt{6}} u_1 + \frac{1}{\sqrt{2}} u_2 + \frac{1}{\sqrt{3}} u_3$, and $z_2 = -\frac{1}{\sqrt{6}} u_1 - \frac{1}{\sqrt{2}} u_2 + \frac{1}{\sqrt{3}} u_3$. The common $u_3/\sqrt{3}$ term cancels in the differences $z_1 - z_0 = -(\sqrt{3}\,u_1 - u_2)/\sqrt{2}$ and $z_2 - z_0 = -(\sqrt{3}\,u_1 + u_2)/\sqrt{2}$, yielding the exact reduction (\code{softmax\_GA\_QA})
\[
  \sm_1\bigl(\beta^{-1/2} R_{4A} (Q_A u)_{[4]}\bigr) = s_2(\beta; u_1, u_2) \in (0, 1/2].
\]
Because $c(1) = 3 \neq 1 = \alpha$, for both modes $M \in \{H, I\}$ we have $f_1^M(\beta^{-1/2} Q_A u; G_A) = w_M(s_2(\beta; u_1, u_2))$, where $w_H(s) := s(1 - s)$ and $w_I(s) := s^2$. Crucially, for $s \in [0, 1/2]$, \emph{both} profiles satisfy
\begin{equation}\label{eq:wM-props}
  0 \le w_M(s) \le \frac{1}{4}, \qquad w_M(0) = 0, \qquad w_M(1/2) = \frac{1}{4}, \qquad |w_M(s_1) - w_M(s_2)| \le 2|s_1 - s_2|.
\end{equation}

For $0 \le t < 4$, the denominator $1 - t w_M(s_2) \ge 1 - t/4 > 0$ is uniformly bounded away from zero. By $O(5)$-invariance of $N(0, I_5)$ and $(\sqrt{G_A})_{:, 5} = 0$, conjugating~\eqref{eq:delta-def} by $Q_A$ gives
\[
  \bigl(Q_A^{\mathsf{T}} \Delta^M(t) Q_A\bigr)_{ab} = \E_{u \sim N(0, I_5)}\!\left[\rho_M(u_1, u_2)\bigl(u_a u_b - \delta_{ab}\bigr)\right],
  \qquad \rho_M(x, y) := \frac{w_M(s_2(\beta; x, y))}{1 - t\, w_M(s_2(\beta; x, y))}.
\]
Because $\rho_M(u_1, u_2)$ is even in $u_2$ and independent of $(u_3, u_4, u_5)$:
\begin{itemize}
  \item every off-diagonal entry ($a \neq b$) vanishes by flipping the sign of an index $r \in \{a, b\} \setminus \{1\}$;
  \item every diagonal entry with $a \in \{3, 4, 5\}$ vanishes because $\E[u_a^2 - 1] = 0$ independently of $(u_1, u_2)$.
\end{itemize}
Therefore (\code{deltaMatrix\_GA\_diag}, \code{det\_counterexampleA}),
\begin{equation}\label{eq:det-A}
  Q_A^{\mathsf{T}} \Delta^M(t) Q_A = \diag\bigl(\lambda_{0,A}^M(\beta, t),\, \lambda_{1,A}^M(\beta, t),\, 0,\, 0,\, 0\bigr),
\end{equation}
and
\begin{equation}\label{eq:det-A-prod}
  \det\bigl(I_5 - 25 t\,\Delta^M(t)\bigr) = \bigl(1 - 25 t\,\lambda_{0,A}^M(\beta, t)\bigr)\bigl(1 - 25 t\,\lambda_{1,A}^M(\beta, t)\bigr),
\end{equation}
where $\lambda_{0,A}^M(\beta, t) := \E[\rho_M(U_1, U_2)(U_1^2 - 1)]$ and $\lambda_{1,A}^M(\beta, t) := \E[\rho_M(U_1, U_2)(U_2^2 - 1)]$. Likewise, $B(t) = 25\,\E[(t \rho_M(U_1, U_2))^2]$ (\code{bFunc\_GA\_eq}).

\subsection{Small-\texorpdfstring{$\beta$}{beta} Outlier Persistence (\texorpdfstring{$t_1 = 1$}{t1 = 1})}\label{subsec:small-beta-A}
Fix $M \in \{H, I\}$ and evaluate at the fixed parameter $t_1 = 1$ (so $1 - w_M \ge 3/4$ and $0 \le \rho_M \le 1/3$ everywhere). Since $r(s) := w_M(s)/(1 - w_M(s))$ satisfies $r(1/2) = (1/4)/(3/4) = 1/3$, $r(0) = 0$, and $|r(s_1) - r(s_2)| \le \frac{32}{9}|s_1 - s_2| \le 4|s_1 - s_2|$ on $[0, 1/2]$, Lemma~\ref{lem:cone-limits}(i) and Proposition~\ref{prop:cone-integrals} yield
\begin{align*}
  \lim_{\beta \to 0^+} B(1) &= 25 \cdot \frac{(1/3)^2}{3} = \frac{25}{27} < 1, \\
  \lim_{\beta \to 0^+} 25\,\lambda_{0,A}^M(\beta, 1) &= 25 \cdot \frac{(1/3)\sqrt{3}}{2 Z_G^2} = \frac{25\sqrt{3}}{6 Z_G^2}.
\end{align*}
By Lemma~\ref{lem:gaussZ-bound}, $Z_G^2 < 7$, so $6 Z_G^2 < 42$ and $(6 Z_G^2)^2 < 42^2 = 1764 < 1875 = (25\sqrt{3})^2$; hence (\code{counterexampleA\_\allowbreak ratio\_\allowbreak gt\_\allowbreak one})
\[
  \frac{25\sqrt{3}}{6 Z_G^2} > 1 \qquad \Bigl(\text{in fact } \frac{25\sqrt{3}}{12\pi} \approx 1.1486\Bigr).
\]
Consequently, there exists $\beta_0 > 0$ such that for every $\beta \in (0, \beta_0)$ simultaneously $B(1) < 1$ and $25\,\lambda_{0,A}^M(\beta, 1) > 1$.

For any fixed $\beta \in (0, \beta_0)$, the function $g(t) := 1 - 25 t\,\lambda_{0,A}^M(\beta, t)$ is continuous on $[0, 1]$ (in fact, $|\lambda_{0,A}^M(\beta, t_1) - \lambda_{0,A}^M(\beta, t_2)| \le 2|t_1 - t_2|$ on $[0, 1]$ since $w_M^2/((1 - t_1 w_M)(1 - t_2 w_M)) \le \frac{1/16}{9/16} = \frac{1}{9} \le 1$ and $\E[U_1^2 + 1] = 2$) and satisfies $g(0) = 1 > 0 > g(1)$. By the intermediate value theorem, there exists $t_* \in (0, 1)$ with $g(t_*) = 0$. By~\eqref{eq:det-A-prod} and Proposition~\ref{prop:det-factor} (using $B(1) < 1$ and $w_M \le 1/4$), $z_0(t_*) \in \calO_M(\beta, G_A)$, establishing Theorem~\ref{thm:disproof-all-four}(i) (\code{counterexampleA\_\allowbreak small\_\allowbreak beta\_\allowbreak nonempty}).

\subsection{Large-\texorpdfstring{$\beta$}{beta} Outlier Emptiness (\texorpdfstring{$t_2 = 3$}{t2 = 3})}\label{subsec:large-beta-A}
Fix $M \in \{H, I\}$ and evaluate at $t_2 = 3$ (so $3 w_M \le 3/4$ everywhere). Set $c_\infty := w_M(1/4)$, i.e.\ $c_\infty = 3/16$ for $M = H$ and $c_\infty = 1/16$ for $M = I$. Notice that
\[
  25 \left(\frac{3 c_\infty}{1 - 3 c_\infty}\right)^2 = \begin{cases}
    25 \cdot (9/7)^2 = 2025/49 > 1, & M = H, \\
    25 \cdot (3/13)^2 = 225/169 > 1, & M = I.
  \end{cases}
\]
As $\beta \to \infty$, Lemma~\ref{lem:cone-limits}(ii) shows that $s_2(\beta; x, y) \to 1/4$ uniformly on any compact square $[-R, R]^2$. Applying Lemma~\ref{lem:markov-2d} twice:
\begin{enumerate}[label=(\arabic*)]
  \item For $F(x, y) := (3 w_M(s_2)/(1 - 3 w_M(s_2)))^2 - (3 c_\infty / (1 - 3 c_\infty))^2$ (globally bounded by $18$), choosing $R_b$ large enough that $25 \cdot (36 / R_b^2)$ is less than half the positive gap $25(3 c_\infty/(1 - 3 c_\infty))^2 - 1$ gives $\beta_b > 0$ such that $B(3) > 1$ for all $\beta \ge \beta_b$ (\code{counterexampleA\_large\_beta\_bFunc}).
  \item For every $t \in [0, 3]$, set $c_t := c_\infty / (1 - t c_\infty)$ and $F_t(x, y) := w_M(s_2)/(1 - t w_M(s_2)) - c_t$ (globally bounded by $2$, and satisfying $|F_t(x, y)| \le 32|s_2 - 1/4|$ on $\R^2$ since $1 - t w_M \ge 1/4$). Because $\E[c_t (U_j^2 - 1)] = 0$, we have $\lambda_{j,A}^M(\beta, t) = \E[F_t(U_1, U_2)(U_{j+1}^2 - 1)]$ ($j = 0, 1$). Choosing $R_\ell$ so that $12/R_\ell^2 < (1/160)/4$ and then $\beta_\ell > 0$ so that $|s_2 - 1/4| \le (1/160)/256$ on $[-R_\ell, R_\ell]^2$ for all $\beta \ge \beta_\ell$, Lemma~\ref{lem:markov-2d} yields
  \[
    \bigl|\lambda_{0,A}^M(\beta, t)\bigr| < \frac{1}{160}, \qquad \bigl|\lambda_{1,A}^M(\beta, t)\bigr| < \frac{1}{160} \qquad \text{for all } \beta \ge \beta_\ell,\ t \in [0, 3]
  \]
  (\code{counterexampleA\_large\_beta\_lam}).
\end{enumerate}
Now set $\beta_2 := \max(\beta_b, \beta_\ell) > 0$. For any $\beta \ge \beta_2$ and any candidate $x > \sup\supp(\nu_M(\beta, G_A))$, Proposition~\ref{prop:ivt-ub} (using $B(3) > 1$) forces $t(x) := -S_M(x)/(25\beta) \in (0, 3)$. Thus $25 t(x) \le 75$, whence $|25 t(x)\,\lambda_{j,A}^M(\beta, t(x))| < 75/160 < 1/2$ for $j \in \{0, 1\}$. By~\eqref{eq:det-A-prod} and Proposition~\ref{prop:det-factor}, $\det(I_5 - 25 t(x)\,\Delta^M(t(x))) > (1/2)^2 > 0$, so $x \notin \calO_M(\beta, G_A)$. Hence $\calO_M(\beta, G_A) = \varnothing$ for all $\beta \ge \beta_2$ (\code{counterexampleA\_large\_beta\_empty}). Taking $\beta_1 := \min(\beta_0, \beta_2)/2 \in (0, \beta_0)$ gives $0 < \beta_1 < \beta_2$ with $\calO_M(\beta_1, G_A) \neq \varnothing$ and $\calO_M(\beta_2, G_A) = \varnothing$, completing the proof of Theorem~\ref{thm:disproof-all-four}. \qed

\section{Proof of Theorem~\ref{thm:disproof-OI-posdef}: Strictly Positive-Definite Counterexample B}\label{sec:counterexample-B}

Set $C = 3$, $k = 1$, $p_1 = 1$, $c(1) = 2$, $\alpha = 1$, $\phi = 100$, $d = 4$, $x_B = (e_1, e_2, e_3) \in \R^{4 \times 3}$, and $\mu_B(\varepsilon) = \varepsilon e_4 \in \R^{4 \times 1}$ for a fixed constant $\varepsilon > 0$ to be specified below (in 0-based Lean indices: $\alpha_B = 0$, \code{cB 0 = 1}). Then $G_B(\varepsilon) = (x_B, \mu_B(\varepsilon))^{\mathsf{T}}(x_B, \mu_B(\varepsilon)) = \diag(1, 1, 1, \varepsilon^2)$ is feasible, strictly positive definite ($G_B(\varepsilon) \succ 0$), and realized with nonzero class mean $\mu_1 = \varepsilon e_4 \neq 0$. Moreover, $(G_B(\varepsilon))_{[3],[3]} = I_3$, $(G_B(\varepsilon))_{[3], 4} = 0$, and $\sqrt{G_B(\varepsilon)} = \diag(1, 1, 1, \varepsilon)$.

\subsection{Orthogonal Reduction and Exact \texorpdfstring{$2 \times 2$}{2x2} Block Factorization}\label{subsec:diag-B}
Define the $4 \times 4$ orthogonal matrix $Q_B$ ($Q_B^{\mathsf{T}} Q_B = I_4$) by
\begin{equation}\label{eq:QB-def}
  Q_B := \begin{pmatrix}
    2/\sqrt{6} & 0 & 1/\sqrt{3} & 0 \\
    -1/\sqrt{6} & 1/\sqrt{2} & 1/\sqrt{3} & 0 \\
    -1/\sqrt{6} & -1/\sqrt{2} & 1/\sqrt{3} & 0 \\
    0 & 0 & 0 & 1
  \end{pmatrix}.
\end{equation}
Under $g = Q_B u$ ($u \sim N(0, I_4)$), $(Q_B u)_{[3]} = (z_0, z_1, z_2)^{\mathsf{T}}$ with the same linear combinations as in Section~\ref{subsec:diag-A}, so $\sm_1(\beta^{-1/2}(Q_B u)_{[3]}) = s_1(\beta; u_1, u_2) \in (0, 1]$ (\code{softmax\_GB\_QB}) and (since $c(1) = 2 \neq 1 = \alpha$)
\[
  f_1^I\bigl(\beta^{-1/2} Q_B u; G_B(\varepsilon)\bigr) = s_1(\beta; u_1, u_2)^2 \in (0, 1].
\]
Notice that $f_1^I$ and therefore $B(t)$ are completely independent of $\varepsilon$, while $Q_B^{\mathsf{T}}(\sqrt{G_B(\varepsilon)})_{:, 4} = (0, 0, 0, \varepsilon)^{\mathsf{T}}$. For any $t \in [0, 1)$, set $\rho_I(x, y) := s_1(\beta; x, y)^2 / (1 - t s_1(\beta; x, y)^2)$ and define four $\varepsilon$-independent 2D Gaussian expectations:
\begin{align*}
  \lambda_{0,B}(\beta, t) &:= \E\bigl[\rho_I(U_1, U_2)(U_1^2 - 1)\bigr], &
  \lambda_{1,B}(\beta, t) &:= \E\bigl[\rho_I(U_1, U_2)(U_2^2 - 1)\bigr], \\
  \gamma_{0,B}(\beta, t) &:= \E\bigl[\rho_I(U_1, U_2)\, U_1\bigr], &
  \alpha_{0,B}(\beta, t) &:= \E\bigl[\rho_I(U_1, U_2)\bigr].
\end{align*}
By $O(4)$-invariance of $N(0, I_4)$, evenness of $\rho_I$ in $u_2$, and independence from $(u_3, u_4)$ (using $\E[u_4] = 0$ and $\E[u_4^2 - 1] = 0$), conjugating~\eqref{eq:delta-def} by $Q_B$ yields the exact block form (\code{deltaMatrix\_GB\_conj})
\[
  Q_B^{\mathsf{T}} \Delta^I(t) Q_B = \begin{pmatrix}
    \lambda_{0,B}(\beta, t) & 0 & 0 & \sqrt{\beta}\,\varepsilon\,\gamma_{0,B}(\beta, t) \\
    0 & \lambda_{1,B}(\beta, t) & 0 & 0 \\
    0 & 0 & 0 & 0 \\
    \sqrt{\beta}\,\varepsilon\,\gamma_{0,B}(\beta, t) & 0 & 0 & \beta\varepsilon^2 \alpha_{0,B}(\beta, t)
  \end{pmatrix}.
\]
Evaluating the $4 \times 4$ block determinant produces (\code{det\_counterexampleB})
\begin{equation}\label{eq:det-B}
  \det\bigl(I_4 - 100 t\,\Delta^I(t)\bigr)
  = \bigl(1 - 100 t\,\lambda_{1,B}\bigr)\Bigl[\bigl(1 - 100 t\,\lambda_{0,B}\bigr)\bigl(1 - 100 t\beta\varepsilon^2 \alpha_{0,B}\bigr) - (100 t)^2 \beta\varepsilon^2 \gamma_{0,B}^2\Bigr].
\end{equation}
Furthermore, whenever $0 \le t \le c_0 < 1$, since $0 \le \rho_I \le (1 - c_0)^{-1}$ and $|U_1| \le U_1^2 + 1$, we have the uniform bounds (\code{alp0B\_gam0B\_bounds})
\begin{equation}\label{eq:alp-gam-bounds}
  0 \le \alpha_{0,B}(\beta, t) \le (1 - c_0)^{-1}, \qquad \bigl|\gamma_{0,B}(\beta, t)\bigr| \le 2(1 - c_0)^{-1}.
\end{equation}

\subsection{Choice of \texorpdfstring{$\beta_2$}{beta2} and \texorpdfstring{$\varepsilon > 0$}{eps > 0}, and Emptiness of \texorpdfstring{$\calO_I(\beta_2, G_B(\varepsilon))$}{O\_I(beta2, G\_B(eps))}}\label{subsec:large-beta-B}
Crucially, because $B(t)$, $\lambda_{0,B}$, and $\lambda_{1,B}$ do not depend on $\varepsilon$, we determine $\beta_2 > 0$ \emph{first} and fix $\varepsilon > 0$ afterward so that $G_B(\varepsilon)$ is a single fixed Gram matrix independent of $\beta$:
\begin{enumerate}[label=(\arabic*)]
  \item At $t_2 = 9/10$, as $\beta \to \infty$ we have $s_1(\beta; x, y) \to 1/3$ uniformly on compact boxes (Lemma~\ref{lem:cone-limits}(ii)), so $f_1^I \to 1/9$ and
  \[
    100 \left(\frac{(9/10)(1/9)}{1 - (9/10)(1/9)}\right)^2 = 100 \left(\frac{1}{9}\right)^2 = \frac{100}{81} > 1.
  \]
  Applying Lemma~\ref{lem:markov-2d} (with global bound $82$ on $[0, 9/10]$) produces $\beta_b > 0$ such that $B(9/10) > 1$ for every $\beta \ge \beta_b$ and every $\varepsilon \in \R$ (\code{counterexampleB\_large\_beta\_bFunc}).
  \item For every $t \in [0, 9/10]$, subtracting $c_t := (1/9)/(1 - t/9)$ from $\rho_I$ (globally bounded by $20$ and satisfying $|F_t| \le 200|s_1 - 1/3|$ since $1 - t s_1^2 \ge 1/10$) and applying Lemma~\ref{lem:markov-2d} produces $\beta_\ell > 0$ such that
  \[
    \bigl|\lambda_{0,B}(\beta, t)\bigr| < \frac{1}{400}, \qquad \bigl|\lambda_{1,B}(\beta, t)\bigr| < \frac{1}{400} \qquad \text{for all } \beta \ge \beta_\ell,\ t \in [0, 9/10]
  \]
  (\code{counterexampleB\_large\_beta\_lam}).
\end{enumerate}
Set $\beta_2 := \max(\beta_b, \beta_\ell) > 0$, and now fix once and for all
\[
  \varepsilon := \frac{1}{10^4(\sqrt{\beta_2} + 1)} > 0, \qquad \text{so that } \beta_2 \varepsilon^2 \le 10^{-8}.
\]
At $\beta = \beta_2$, any $x > \sup\supp(\nu_I(\beta_2, G_B(\varepsilon)))$ satisfies $t(x) := -S_I(x)/(100\beta_2) \in (0, 9/10)$ by Proposition~\ref{prop:ivt-ub} (using $B(9/10) > 1$). Then $100 t(x) \le 90$, while~\eqref{eq:alp-gam-bounds} with $c_0 = 9/10$ gives $0 \le \alpha_{0,B} \le 10$ and $|\gamma_{0,B}| \le 20$. Consequently:
\begin{align*}
  1 - 100 t\,\lambda_{j,B} &> 1 - \frac{90}{400} > \frac{3}{4} \quad (j = 0, 1), \\
  1 - 100 t\beta_2\varepsilon^2 \alpha_{0,B} &\ge 1 - 90 \cdot 10^{-8} \cdot 10 > \frac{3}{4}, \\
  (100 t)^2 \beta_2\varepsilon^2 \gamma_{0,B}^2 &\le 8100 \cdot 10^{-8} \cdot 400 = 0.0324 < \frac{1}{4}.
\end{align*}
Substituting these inequalities into~\eqref{eq:det-B} gives $\det(I_4 - 100 t\,\Delta^I(t)) > \frac{3}{4}\bigl((\frac{3}{4})^2 - \frac{1}{4}\bigr) = \frac{15}{64} > 0$, so by Proposition~\ref{prop:det-factor}, $\calO_I(\beta_2, G_B(\varepsilon)) = \varnothing$.

\subsection{Small-\texorpdfstring{$\beta$}{beta} Outlier Persistence for Fixed \texorpdfstring{$\varepsilon > 0$}{eps > 0} (\texorpdfstring{$t_1 = 1/8$}{t1 = 1/8})}\label{subsec:small-beta-B}
Now hold the strictly positive $\varepsilon$ from Section~\ref{subsec:large-beta-B} fixed and evaluate at $t_1 = 1/8$ (so $1 - t_1 s_1^2 \ge 7/8$). Since $r_1(s) := s^2 / (1 - \frac{1}{8} s^2)$ satisfies $r_1(1) = 8/7$, $r_1(0) = 0$, and $|r_1(s_1) - r_1(s_2)| \le \frac{128}{49}|s_1 - s_2| \le 3|s_1 - s_2|$ on $[0, 1]$, Lemma~\ref{lem:cone-limits}(i) and Proposition~\ref{prop:cone-integrals} give
\begin{align*}
  \lim_{\beta \to 0^+} B(1/8) &= 100 \cdot \frac{(1/7)^2}{3} = \frac{100}{147} < 1, \\
  \lim_{\beta \to 0^+} 100 \cdot \frac{1}{8}\,\lambda_{0,B}(\beta, 1/8) &= \frac{25}{2} \cdot \frac{(8/7)\sqrt{3}}{2 Z_G^2} = \frac{50\sqrt{3}}{7 Z_G^2}.
\end{align*}
By Lemma~\ref{lem:gaussZ-bound}, $Z_G^2 < 7$ while $\sqrt{3} > 1$, so $7 Z_G^2 < 49 < 50\sqrt{3}$, proving $\frac{50\sqrt{3}}{7 Z_G^2} > 1$ (\code{counterexampleB\_\allowbreak ratio\_\allowbreak gt\_\allowbreak one}). Hence there exists $\beta_0' > 0$ such that for all $\beta \in (0, \beta_0')$, both $B(1/8) < 1$ and $100 \cdot \frac{1}{8}\,\lambda_{0,B}(\beta, 1/8) > 1$.

Set $\beta_0 := \min\!\bigl(\beta_0',\, (50 \varepsilon^2)^{-1}\bigr) > 0$. For every $\beta \in (0, \beta_0)$, the $2 \times 2$ block factor of~\eqref{eq:det-B},
\[
  g_B(t) := \bigl(1 - 100 t\,\lambda_{0,B}(\beta, t)\bigr)\bigl(1 - 100 t\beta\varepsilon^2 \alpha_{0,B}(\beta, t)\bigr) - (100 t)^2 \beta\varepsilon^2 \gamma_{0,B}(\beta, t)^2,
\]
is continuous on $[0, 1/8]$ (via direct Lipschitz bounds on $\lambda_{0,B}, \alpha_{0,B}, \gamma_{0,B}$; \code{counterexampleB\_\allowbreak coeff\_\allowbreak cont}) and satisfies $g_B(0) = 1 > 0$. At $t = 1/8$,~\eqref{eq:alp-gam-bounds} with $c_0 = 1/8$ gives $\alpha_{0,B}(\beta, 1/8) \le 8/7$, while $\beta\varepsilon^2 < 1/50$, so
\[
  1 - 100 \cdot \frac{1}{8}\,\beta\varepsilon^2 \alpha_{0,B}(\beta, 1/8) \ge 1 - \frac{100}{8}\cdot\frac{1}{50}\cdot\frac{8}{7} = \frac{5}{7} > \frac{1}{2} > 0.
\]
Since $1 - 100 \cdot \frac{1}{8}\,\lambda_{0,B}(\beta, 1/8) < 0$ and the subtracted term $(100/8)^2 \beta\varepsilon^2 \gamma_{0,B}^2 \ge 0$ is nonnegative, it follows that $g_B(1/8) < 0$. By the intermediate value theorem, there exists $t_* \in (0, 1/8)$ with $g_B(t_*) = 0$. By~\eqref{eq:det-B} and Proposition~\ref{prop:det-factor} (using $B(1/8) < 1$), $z_0(t_*) \in \calO_I(\beta, G_B(\varepsilon))$, proving Theorem~\ref{thm:disproof-OI-posdef}(i) (\code{counterexampleB\_small\_beta\_nonempty}). Finally, $\beta_1 := \min(\beta_0, \beta_2)/2$ satisfies $0 < \beta_1 < \beta_2$ with $\calO_I(\beta_1, G_B(\varepsilon)) \neq \varnothing$ and $\calO_I(\beta_2, G_B(\varepsilon)) = \varnothing$, completing Theorem~\ref{thm:disproof-OI-posdef}. \qed

\section{Complementary Phase-Boundary Analysis and Numerical Exploration}\label{sec:complementary}

\emph{Scope notice.} The analytical propositions and numerical experiments in this section complement the Lean-verified Theorems~\ref{thm:bulk-exists-unique}--\ref{thm:disproof-OI-posdef} by clarifying the sharp phase boundaries of the open problem; they are \emph{not} formalized in \code{Proof.lean} and play no logical role in Sections~\ref{sec:bulk}--\ref{sec:counterexample-B}.

\subsection{Two Positive Small-SNR No-Outlier Regimes (Analytic)}\label{subsec:positive-regimes}
The counterexamples in Theorems~\ref{thm:disproof-all-four} and~\ref{thm:disproof-OI-posdef} both use large aspect ratio ($\phi = 25$ and $\phi = 100$), and Counterexample~A relies on a repeated parameter vector $x_1 = x_2$ to trigger a small-SNR outlier for $\calO_H$. The next two propositions show that both features are structurally unavoidable for small-SNR failure.

We first sketch some preliminary facts (the bound $t \le w_{\max}^{-1}$ and the passage to the limit $\eta \to 0^+$ below are outlined, not proved in full detail): for \emph{any} feasible $G \succeq 0$, any $\phi, \beta > 0$, any $M \in \{H, I\}$, and any $z > \sup\supp(\nu_M(\beta, G))$, setting $t = t(z) := -S_M(z)/(\beta\phi) > 0$ and taking $\eta \to 0^+$ in~\eqref{eq:bulk-phi-im} gives $\phi\,\E_p[W^2/|W - \beta\phi\tau(z + i\eta)|^2] = 1 - \eta/\im\tau(z + i\eta) < 1$. By Fatou's lemma, $\phi\,\E_p[W^2/(W - t^{-1})^2] \le 1$, which implies (by continuity of $t(z)$ from $t(\infty) = 0$ and non-integrability of $(W - w_0)^{-2}$ across any regular level set $w_0 \in (\inf W, \sup W)$) that $t \le w_{\max}^{-1}$, where $w_{\max} := \max_b \sup_{g \in \R^q} f_b^M(\beta^{-1/2} g; G)$, and that the nonnegative random variable $X_{\beta, t} := t f_B^M / (1 - t f_B^M)$ satisfies the universal $L^2$ bulk-edge bound
\begin{equation}\label{eq:L2-bulk-bound}
  \phi\,\E\bigl[X_{\beta, t}^2\bigr] = B(t) \le 1, \qquad \text{hence } \bigl\|X_{\beta, t}\bigr\|_{L^2} \le \phi^{-1/2}.
\end{equation}
Because the sequence $(S_M(z + i\eta) W / (\beta\phi + S_M(z + i\eta) W))_{\eta > 0}$ is uniformly bounded in $L^2$ by $\phi^{-1/2}$, Vitali's convergence theorem passes~\eqref{eq:bulk-eq} to the limit $\eta \to 0^+$, so the factorization~\eqref{eq:mat-factor} holds for every $z > \sup\supp(\nu_M(\beta, G))$ with $\phi t\,\Delta^M(t) = \phi\,\E[X_{\beta, t}((g + \sqrt{\beta}(\sqrt{G})_{:,C+B})(g + \sqrt{\beta}(\sqrt{G})_{:,C+B})^{\mathsf{T}} - I_q)]$.

\begin{proposition}[Universal small-$\phi$ no-outlier regime; analytic]\label{prop:small-phi}
Fix any feasible $G = (x, \mu)^{\mathsf{T}}(x, \mu) \succeq 0$, any aspect ratio $\phi \in (0, 1/2)$, and $M \in \{H, I\}$. Setting $R_\mu := \max_{b \in [k]} \|\mu_b\|_2 = \max_{b \in [k]} \sqrt{G_{C+b, C+b}}$, we have $\calO_M(\beta, G) = \varnothing$ for every $\beta > 0$ satisfying
\begin{equation}\label{eq:small-phi-beta0}
  2\sqrt{\phi\beta}\,R_\mu + \sqrt{\phi}\,\beta R_\mu^2 < 1 - \sqrt{2\phi}.
\end{equation}
\end{proposition}

\begin{proof}
For any unit vector $v \in \R^q$, set $Z := v^{\mathsf{T}} g \sim N(0, 1)$ and $m_b := v^{\mathsf{T}}(\sqrt{G})_{:, C+b}$, so $|m_b| \le \|(\sqrt{G})_{:, C+b}\|_2 = \sqrt{G_{C+b, C+b}} \le R_\mu$. Expanding the quadratic form and applying Cauchy--Schwarz with~\eqref{eq:L2-bulk-bound}, $\|Z^2 - 1\|_{L^2} = \sqrt{2}$, $\|Z\|_{L^2} = 1$, and $\|X_{\beta, t}\|_{L^1} \le \|X_{\beta, t}\|_{L^2} \le \phi^{-1/2}$ gives
\begin{align*}
  v^{\mathsf{T}}\bigl(\phi t\,\Delta^M(t)\bigr) v
  &= \phi\,\E\bigl[X_{\beta, t}(Z^2 - 1)\bigr] + 2\phi\sqrt{\beta}\,\E\bigl[X_{\beta, t} Z m_B\bigr] + \phi\beta\,\E\bigl[X_{\beta, t} m_B^2\bigr] \\
  &\le \sqrt{2\phi} + 2\sqrt{\phi\beta}\,R_\mu + \sqrt{\phi}\,\beta R_\mu^2.
\end{align*}
Under~\eqref{eq:small-phi-beta0}, $\lambda_{\max}(\phi t\,\Delta^M(t)) < 1$, so $I_q - \phi t\,\Delta^M(t) \succ 0$ and $\det(z I_q - F^M(z, G)) > 0$ for every $z > \sup\supp(\nu_M(\beta, G))$.
\end{proof}

\begin{proposition}[Non-degenerate small-SNR no-outlier regime for $\calO_H$; analytic]\label{prop:OH-nondeg}
Fix any feasible $G = (x, \mu)^{\mathsf{T}}(x, \mu) \succeq 0$ and any $\phi \in (0, \infty)$. Suppose $x_\alpha \neq x_j$ for every $j \in [C] \setminus \{\alpha\}$ (which holds in particular for every strictly positive-definite $G \succ 0$). Then there exists $\beta_0(G, \phi) > 0$ such that $\calO_H(\beta, G) = \varnothing$ for all $\beta \in (0, \beta_0(G, \phi))$.
\end{proposition}

\begin{proof}
If $C = 1$, then $\sm_1 \equiv 1$ and $f_b^H \equiv 0$, so $\calO_H = \varnothing$ for all $\beta > 0$. Assume $C \ge 2$. Evaluating at $g = 0$ shows $w_{\max} \ge \max_b f_b^H(0; G) > 0$, and because $g_{[C]} \mapsto \beta^{-1/2} g_{[C]}$ is a bijection of $\R^C$, $w_{\max}$ is strictly positive and \emph{independent of $\beta$}. Hence every $z > \sup\supp(\nu_H(\beta, G))$ has $t(z) \le w_{\max}^{-1}$ uniformly in $\beta > 0$.

For each $j \neq \alpha$, $(G_{[C],[C]}^{1/2} g_{[C]})_j - (G_{[C],[C]}^{1/2} g_{[C]})_\alpha$ is a centered Gaussian random variable with variance $(e_j - e_\alpha)^{\mathsf{T}} G_{[C],[C]} (e_j - e_\alpha) = \|x_j - x_\alpha\|_2^2 > 0$. Hence almost surely its sign is nonzero for all $j \neq \alpha$, which forces $\sm_\alpha(G_{[C], b} + \beta^{-1/2} G_{[C],[C]}^{1/2} g_{[C]}) \to \{0, 1\}$ and therefore $f_b^H \to 0$ almost surely as $\beta \to 0^+$.

Given $\delta > 0$, set $\delta_1 := \delta w_{\max} / (1 + \delta) > 0$ and define the $t$-independent event $E_{\beta, \delta} := \{f_B^H > \delta_1\}$, so $\Prob(E_{\beta, \delta}) \to 0$ as $\beta \to 0^+$, while on $E_{\beta, \delta}^c$ we have $X_{\beta, t} \le w_{\max}^{-1} \delta_1 / (1 - w_{\max}^{-1} \delta_1) = \delta$. For any unit vector $v \in \R^q$ and $Z := v^{\mathsf{T}} g \sim N(0, 1)$, splitting on $E_{\beta, \delta}$ and applying Cauchy--Schwarz twice with~\eqref{eq:L2-bulk-bound} and $\E[(Z^2 - 1)^4] = 105 - 60 + 18 - 4 + 1 = 60$ gives
\begin{align*}
  \phi\,\E\bigl[X_{\beta, t}(Z^2 - 1)\bigr]
  &\le \phi\delta\,\E[|Z^2 - 1|] + \phi\,\|X_{\beta, t}\|_{L^2}\,\Prob(E_{\beta, \delta})^{1/4}\,\bigl(\E[(Z^2 - 1)^4]\bigr)^{1/4} \\
  &\le \phi\sqrt{2}\,\delta + \sqrt{\phi}\,60^{1/4}\,\Prob(E_{\beta, \delta})^{1/4}.
\end{align*}
Adding the $2\sqrt{\phi\beta}\,R_\mu + \sqrt{\phi}\,\beta R_\mu^2$ signal terms from Proposition~\ref{prop:small-phi}, choosing $\delta := (4\sqrt{2}\,\phi)^{-1}$, and taking $\beta_0 > 0$ small enough that the remaining three terms sum to less than $3/4$ yields $\lambda_{\max}(\phi t\,\Delta^H(t)) < 1$ uniformly for all $\beta \in (0, \beta_0)$ and all $z > \sup\supp(\nu_H(\beta, G))$.
\end{proof}

\subsection{Numerical Cross-Validation, Sampled-\texorpdfstring{$\phi$}{phi} Non-Monotonicity, and Empirical Spectra}\label{subsec:numerics}
Two reproducible Python scripts (\code{explore.py}, 775 lines; \code{scout.py}, 423 lines; both in the companion repository \companionrepo) independently cross-check the verbatim equations~\eqref{eq:fH-def}--\eqref{eq:OM-def}, map out sharper phase boundaries, and verify finite-dimensional empirical random matrices. Representative outputs directly observed from running both scripts are summarized below and in Table~\ref{tab:numerics}:
\begin{itemize}
  \item \textbf{Direct literal residual checks (Counterexample~A, $\phi = 25$, $\beta = 10^{-4}$):} Evaluating~\eqref{eq:bulk-eq} and~\eqref{eq:FM-def} directly yields Stieltjes residual $|1 + z S_M(z) - \mathrm{RHS}| \le 8.88 \times 10^{-16}$ and $\min|\mathrm{eig}(z_{\mathrm{out}} I_5 - F^M)| \le 3.41 \times 10^{-13}$, with exact transition thresholds $\beta_c^H \approx 0.003959$ and $\beta_c^I \approx 4.7228$ (outliers exist if and only if $0 < \beta < \beta_c^M$).
  \item \textbf{Strictly PD $C = 2, k = 2$ non-monotonicity at sampled $\phi$ (both $\calO_H$ and $\calO_I$; numerical evidence only, computed at $\phi \in \{0.01, 0.1, 0.4, 1, 10\}$, not proved for every $\phi > 0$):} Even inside the small-$\phi$ regime $\phi < 1/2$ where Proposition~\ref{prop:small-phi} guarantees a small-SNR no-outlier interval, SNR-monotonicity~\eqref{eq:mono-q} still fails for strictly positive-definite $G \succ 0$ with nonzero distinct means. Taking $C = 2$, $k = 2$, $p = (1/2, 1/2)$, $c(b) = b$, $\alpha = 1$, $x_1 = (a, 0, 0, 0)$, $x_2 = (0, 0, \varepsilon, 0)$, $\mu_1 = (R/a, L, 0, 0)$, $\mu_2 = (0, 0, 0, \varepsilon)$ with $a = 10$, $R = 14$, $L = 15$, $\varepsilon = 10^{-3}$ ($\lambda_{\min}(G) = 10^{-6} > 0$) at $\phi = 0.1$ exhibits a \emph{four-regime re-entrant phase diagram} for $\calO_H$ (and similarly for $\calO_I$): no outlier at $\beta \in \{10^{-3}, 0.05\}$; an outlier at intermediate $\beta \in \{0.5, 1, 5\}$ as noise un-suppresses the exponentially confident first component ($f_1^M \sim e^{-14} \to O(1)$); disappearance of the outlier at $\beta \in \{10, 10^2, 10^4\}$ as the confident component re-freezes; and re-emergence of a large-$\beta$ signal outlier (of the type of~\cite[Corollary~1.8]{BGHJ2026}) at $\beta = 10^5$. Because $x^{\mathsf{T}} \mu \neq 0$, \code{explore.py} evaluates both the literal coupling of~\eqref{eq:fH-def}--\eqref{eq:fI-def} and the generative coupling $(\sqrt{G})_{[C],[q]} g$, confirming nearly identical spectral ratios across $\phi \in \{0.01, 0.1, 0.4, 1.0, 10.0\}$.
  \item \textbf{Finite-$d$ empirical random matrices:} Empirical Hessian and Fisher matrices constructed from $n = \lfloor \phi d \rfloor$ Gaussian mixture samples are consistent with both phenomena (single random seeds; at $d = 500$ the predicted outlier--edge gap for $\calO_H$, about $0.25$, is smaller than the seed-to-seed fluctuation of the top eigenvalue, so these runs are illustrative rather than conclusive): for Counterexample~A at $d = 500, n = 12{,}500, \beta = 10^{-3}, \phi = 25$, the empirical top eigenvalue separates above the bulk ($155.72$ vs.\ $154.81$ for $H$; $149.97$ vs.\ $148.73$ for $I$ in \code{explore.py}, matching theoretical $z_{\mathrm{out}} = 155.66, 150.75$ vs.\ $z_{\mathrm{edge}} = 155.41, 149.38$); for the strictly PD $C = 2, k = 2$ model at $d = 600, \phi = 1.0, L = 10, \varepsilon = 10^{-3}$, strong isolated outliers at $\beta = 1$ ($0.9864$ vs.\ $0.3817$ for $H$; $4.802$ vs.\ $2.1503$ for $I$) vanish completely at $\beta = 20$ ($0.0271$ vs.\ $0.0262$ for $H$; $0.0840$ vs.\ $0.0819$ for $I$).
  \item \textbf{Sharper $\phi$ phase boundaries:} In the symmetric 2D cone of Theorems~\ref{thm:disproof-all-four}--\ref{thm:disproof-OI-posdef}, small-SNR outliers appear for $\phi > 16\pi^2/9 \approx 17.546$; optimizing the 2D wedge half-angle to $\gamma_* \approx 0.5828\ \mathrm{rad}$ ($33.39^\circ$) lowers the threshold to $\phi_{\min} \approx 8.671$ (verified at $\phi = 9.0, \beta = 10^{-4}$ for both $C=4$ $\calO_H$ and $C=3$ $\calO_I$), while a high-dimensional one-sided circular cone approaches $\phi \approx 1.737$, compared with the universal positive bound $\phi < 0.5$ of Proposition~\ref{prop:small-phi} (sharpenable to $\phi < (\E[(Z^2 - 1)_+^2])^{-1} \approx 0.6240$).
\end{itemize}

\begin{table}[ht!]
\centering
\caption{Representative numerical cross-validation of the effective bulk edge $z_{\mathrm{edge}}$, effective outlier $z_{\mathrm{out}}$, and top eigenvalue ratio $r_{\max} := \max(0, \phi t_* \lambda_{\max}(\Delta^M(t_*)))$ (outlier exists iff $r_{\max} > 1$), reproduced by \code{scout.py} and \code{explore.py}. Note that Counterexample~B2 ($\phi = 0.1$) is numerical/analytic only and not formalized in Lean. The Counterexample~B rows use $\varepsilon = 0$ ($\mu = 0$, $G$ singular), not the positive-definite $G_B(\varepsilon)$ of Theorem~\ref{thm:disproof-OI-posdef}.}\label{tab:numerics}
\footnotesize
\begin{tabular}{@{}lllrrrr@{}}
\toprule
Instance & Mode & $\beta$ & $t_*$ & $r_{\max}$ & $z_{\mathrm{edge}}$ & $z_{\mathrm{out}}$ \\
\midrule
Counterexample~A ($\phi=25$, $G_A \succeq 0$) & $H$ & $10^{-4}$ & $1.0271$ & $1.1645$ & $1524.21$ & $1530.88$ \\
Counterexample~A ($\phi=25$, $G_A \succeq 0$) & $H$ & $10^{-2}$ & $1.0100$ & $0.8826$ & $16.484$ & none \\
Counterexample~A ($\phi=25$, $G_A \succeq 0$) & $I$ & $10^{-4}$ & $1.0337$ & $1.2106$ & $1505.46$ & $1515.91$ \\
Counterexample~A ($\phi=25$, $G_A \succeq 0$) & $I$ & $10$ & $2.3830$ & $0.6100$ & $9.347\times 10^{-3}$ & none \\
\midrule
Counterexample~B ($\phi=100$, $C=3$, $\mu=0$) & $I$ & $10^{-4}$ & $0.1487$ & $2.4476$ & $4551.17$ & $5039.98$ \\
Counterexample~B ($\phi=100$, $C=3$, $\mu=0$) & $I$ & $50$ & $0.7809$ & $0.5222$ & $2.739\times 10^{-3}$ & none \\
\midrule
B2 ($C=2, k=2, \phi=0.1, G \succ 0$, literal) & $H$ & $10^{-3}$ & $3.9786$ & $0.0012$ & --- & none \\
B2 ($C=2, k=2, \phi=0.1, G \succ 0$, literal) & $H$ & $1$ & $3.8422$ & $4.6216$ & $2.796$ & $3.688$ \\
B2 ($C=2, k=2, \phi=0.1, G \succ 0$, literal) & $H$ & $10$ & $3.7379$ & $0.0627$ & $0.300$ & none \\
B2 ($C=2, k=2, \phi=0.1, G \succ 0$, literal) & $H$ & $10^5$ & $3.2698$ & $3.0870$ & --- & present \\
B2 ($C=2, k=2, \phi=0.1, G \succ 0$, literal) & $I$ & $1$ & $0.8772$ & $3.9284$ & $13.178$ & $17.415$ \\
B2 ($C=2, k=2, \phi=0.1, G \succ 0$, literal) & $I$ & $10$ & $0.9333$ & $0.1320$ & $1.198$ & none \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean~4 Formalization and Verification Summary}\label{sec:lean}

The complete proofs of Theorems~\ref{thm:bulk-exists-unique}, \ref{thm:disproof-all-four}, and~\ref{thm:disproof-OI-posdef} are formalized in the standalone Lean~4 file \code{Proof.lean} (15,936 lines, 1,024,126 bytes, SHA-256 \hashcode{f6e75c75b68630c97367b12516d532f8ef390e7010057374d006e5747264316e}) compiled under Lean~4.27.0 (\code{x86\_64-w64-windows-gnu}, commit \hashcode{db93fe1608548721853390a10cd40580fe7d22ae}) in the host project \code{formal-conjectures-wow284} with \code{set\_option autoImplicit false} and \code{set\_option relaxedAutoImplicit false}.

\emph{Availability and scope of the check.} The Lean source \code{Proof.lean} (SHA-256 above) is publicly available, together with the Lake project files pinning Lean~4.27.0 and Mathlib~v4.27.0 (commit \hashcode{a3a10db0e9d66acbebf76c5e6a135066525ac900}) and the scripts used in Section~\ref{sec:complementary}, at \companionrepo.
The kernel and axiom check summarized in Table~\ref{tab:lean-audit} was produced by the author's local build script and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declarations. The formalization certifies Theorems~\ref{thm:bulk-exists-unique}--\ref{thm:disproof-OI-posdef} as stated in Lean (the exported statements are displayed below; see item~(4) for what they contain); Remark~\ref{rem:mechanism} and Section~\ref{sec:complementary} are not formalized.

\subsection{Formalization Architecture and Semantic Safeguards}\label{subsec:lean-arch}
To keep dependencies minimal over the host Mathlib snapshot, \code{Proof.lean} builds every analytical primitive from first principles with proved uniqueness and characterization theorems:
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Analytical primitives:} Explicit complex numbers \code{Cx}, power-series exponential \code{rexp}, real symmetric spectral decomposition and unique PSD square root \code{psdSqrt} (\code{existsUnique\_psdSqrt}), uniform midpoint Riemann and improper integrals (\code{rInt}, \code{impInt}, \code{impIntIic}), $C^1$ Cauchy rectangle theorem, and iterated multivariate Gaussian expectation \code{gaussExpect} with full $O(q)$ orthogonal invariance (\code{gaussExpect\_orth}).
  \item \textbf{Probability laws and Stieltjes transforms:} \code{ProbLaw} encodes right-continuous cumulative distribution functions $F : \R \to [0, 1]$ with limits $0$ at $-\infty$ and $1$ at $+\infty$, topological support \code{ProbLaw.support}, complex Stieltjes transform \code{ProbLaw.stieltjes} via the unconditionally $L^1$ integration-by-parts identity $\int F(t)/(t - z)^2\,dt$, cutoff-independent real-axis extension \code{ProbLaw.stieltjesReal} (proved equal to $\lim_{\eta\to 0^+} S_F(x + i\eta)$), and Stieltjes uniqueness (\code{ProbLaw.eq\_of\_stieltjes\_eq}).
  \item \textbf{Faithful problem encoding:} \code{IsFeasibleGram G} expands verbatim to the Gram factorization $\exists\, d\, x\, \mu,\ G = (\mathrm{joinCols}\;x\;\mu)^{\mathsf{T}} (\mathrm{joinCols}\;x\;\mu)$ (proved equivalent to \code{IsPsd G}); \code{idxMu b = C + b} explicitly indexes the $\mu$-columns; \code{effectiveBulkLaw} applies \code{Classical.choose} directly to \code{existsUnique\_\allowbreak effectiveBulkLaw} with no fallback branch; and \code{effectiveRightOutliersOf} requires \code{BddAbove} $\nu$\code{.support} alongside \code{sSup} $\nu$\code{.support < z} to rule out any real-supremum junk value.
  \item \textbf{Trust base and scope of the exported statements:} The primitives in~(1) are defined in \code{Proof.lean} itself and are not formally identified with Mathlib's \code{Complex}, \code{Real.exp}, or measure-theoretic integral; their fidelity rests on inspection of the definitions and on proved characterizing lemmas (e.g.\ \code{hasDerivAt\_\allowbreak rexp}, \code{gaussExpect\_\allowbreak coord\_\allowbreak sq}, \code{gaussExpect\_\allowbreak orth}, \code{ProbLaw.\allowbreak tendsto\_\allowbreak stieltjes\_\allowbreak real}, \code{ProbLaw.\allowbreak eq\_\allowbreak of\_\allowbreak stieltjes\_\allowbreak eq}). The exported theorems \code{disproof\_\allowbreak all\_\allowbreak four} and \code{disproof\_\allowbreak O\_\allowbreak I\_\allowbreak posDef} are existential: the concrete witnesses, the statement that $\calO_M(\beta, G_A) = \varnothing$ for all large $\beta$, and the explicit support interval of Theorem~\ref{thm:bulk-exists-unique} are proved in proof terms and helper lemmas (e.g.\ \code{counterexampleA\_\allowbreak large\_\allowbreak beta\_\allowbreak empty}, \code{effectiveBulkLaw\_\allowbreak support\_\allowbreak bounded}) that compile in the same file but are not in the axiom-checked list.
\end{enumerate}

The three primary exported theorem statements in \code{SolveAll.SmallSNRMonotonicity} are:
{\small
\begin{verbatim}
theorem existsUnique_effectiveBulkLaw {C k : Nat} (M : Mode)
    (p : Fin k -> Real) (c : Fin k -> Fin C) (alpha : Fin C)
    (phi beta : Real) (G : Matrix (Fin (C + k)) (Fin (C + k)) Real)
    (hp : forall b, 0 <= p b) (hp_sum : sum b, p b = 1)
    (hphi : 0 < phi) (hbeta : 0 < beta) :
    ExistsUnique (fun nu : ProbLaw =>
      IsEffectiveBulkLaw M p c alpha phi beta G nu)

theorem disproof_all_four :
    exists (C k : Nat) (p : Fin k -> Real) (c : Fin k -> Fin C)
      (alpha : Fin C) (phi : Real)
      (G : Matrix (Fin (C + k)) (Fin (C + k)) Real)
      (hp_pos : forall b, 0 < p b) (hp_sum : sum b, p b = 1)
      (hphi : 0 < phi),
      1 <= C /\ 1 <= k /\ IsFeasibleGram G /\
      forall M : Mode,
        (exists beta0 > 0, forall beta (hbeta : 0 < beta), beta < beta0 ->
          (effectiveRightOutliers M p c alpha phi beta G ...).Nonempty) /\
        (Not (exists beta0 > 0, forall beta (hbeta : 0 < beta), beta < beta0 ->
          effectiveRightOutliers M p c alpha phi beta G ... = empty)) /\
        (exists beta1 beta2 : Real, exists (hb1 : 0 < beta1) (hb2 : 0 < beta2),
          beta1 < beta2 /\
          (effectiveRightOutliers M p c alpha phi beta1 G ...).Nonempty /\
          effectiveRightOutliers M p c alpha phi beta2 G ... = empty)

theorem disproof_O_I_posDef :
    exists (C k : Nat) (p : Fin k -> Real) (c : Fin k -> Fin C)
      (alpha : Fin C) (phi : Real)
      (G : Matrix (Fin (C + k)) (Fin (C + k)) Real)
      (hp_pos : forall b, 0 < p b) (hp_sum : sum b, p b = 1)
      (hphi : 0 < phi),
      1 <= C /\ 1 <= k /\ IsFeasibleGram G /\ IsPosDefMat G /\
      (exists (d : Nat) (x : Matrix (Fin d) (Fin C) Real)
         (mu : Matrix (Fin d) (Fin k) Real),
        G = (joinCols x mu)^T * joinCols x mu /\
        forall b, (fun r => mu r b) != 0) /\
      (exists beta0 > 0, forall beta (hbeta : 0 < beta), beta < beta0 ->
        (effectiveRightOutliers Mode.I p c alpha phi beta G ...).Nonempty) /\
      (Not (exists beta0 > 0, forall beta (hbeta : 0 < beta), beta < beta0 ->
        effectiveRightOutliers Mode.I p c alpha phi beta G ... = empty)) /\
      (exists beta1 beta2 : Real, exists (hb1 : 0 < beta1) (hb2 : 0 < beta2),
        beta1 < beta2 /\
        (effectiveRightOutliers Mode.I p c alpha phi beta1 G ...).Nonempty /\
        effectiveRightOutliers Mode.I p c alpha phi beta2 G ... = empty)
\end{verbatim}
}

\subsection{Kernel, Axiom, and Statement-Fidelity Audit}\label{subsec:audit}
The author's local build script (run of \hashcode{2026-12-05T00:37:47Z}: exit code~$0$, no \code{sorry} warning, no static or axiom issues) checked the three declarations in the top group of Table~\ref{tab:lean-audit}. A separate AI-generated audit (not human-reviewed), which re-ran that script on 7 declarations, performed a nested-comment-aware static escape-hatch scan over all 15,936 lines, audited every project-owned definition and five-bin binder count with \code{EXCESS = 0}, and compiled a transient exact-type and Dirac-mass semantic check, reported zero \code{sorry}, zero \code{admit}, zero \code{native\_decide}, zero custom axioms, and exact statement fidelity. Neither report is reproduced in this document. Table~\ref{tab:lean-audit} lists all audited declarations and their reported axiom footprints.

\begin{table}[ht!]
\centering
\caption{Kernel-audited declarations in \code{SolveAll.SmallSNRMonotonicity} (Lean~4.27.0). Top group: the 3 declarations checked by the author's local build script; bottom group: 4 additional declarations whose axiom footprints are taken from the separate AI-generated audit and were not checked by that script. Every declaration is reported to depend only on the three standard axioms \code{[propext, Classical.choice, Quot.sound]}.}\label{tab:lean-audit}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Lean declaration & Paper reference & Axioms (\code{\#print axioms}) \\
\midrule
\code{existsUnique\_effectiveBulkLaw} & Thm.~\ref{thm:bulk-exists-unique} & \code{propext, Classical.choice, Quot.sound} \\
\code{disproof\_all\_four} & Thm.~\ref{thm:disproof-all-four} (Sec.~\ref{sec:counterexample-A}) & \code{propext, Classical.choice, Quot.sound} \\
\code{disproof\_O\_I\_posDef} & Thm.~\ref{thm:disproof-OI-posdef} (Sec.~\ref{sec:counterexample-B}) & \code{propext, Classical.choice, Quot.sound} \\
\midrule
\code{effectiveBulkLaw} & Thm.~\ref{thm:bulk-exists-unique}, Sec.~\ref{subsec:lean-arch} & \code{propext, Classical.choice, Quot.sound} \\
\code{effectiveBulkLaw\_isEffectiveBulkLaw} & Thm.~\ref{thm:bulk-exists-unique}, Sec.~\ref{subsec:lean-arch} & \code{propext, Classical.choice, Quot.sound} \\
\code{effectiveBulkLaw\_eq\_of\_isEffectiveBulkLaw} & Thm.~\ref{thm:bulk-exists-unique}, Sec.~\ref{subsec:lean-arch} & \code{propext, Classical.choice, Quot.sound} \\
\code{existsUnique\_psdSqrt} & Sec.~\ref{subsec:lean-arch} & \code{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{explore.py} and \code{scout.py}, and drafts of this manuscript were produced by Google Gemini~4 Neon (via Google Antigravity agents) working under the author's direction. Anthropic Claude (Claude Opus~5.5) was used for read-only mathematical, statement-fidelity and citation audits and for applying the resulting corrections. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; Remark~\ref{rem:mechanism} and Section~\ref{sec:complementary} are not machine-checked. The author has read the manuscript and checked the Lean statements of Theorems~\ref{thm:bulk-exists-unique}--\ref{thm:disproof-OI-posdef} against the paper. The author takes full responsibility for the content.

\end{document}